\documentclass[12pt,oneside]{article}
\usepackage[paperwidth=7.5in,paperheight=10in,textwidth=5.55in,textheight=7.95in,centering,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{23,65,92}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sharp entropy bounds and stability for union-closed families at small frequencies},pdfauthor={David Ganz}}
\allowdisplaybreaks[2]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}{Proposition}[section]

\newtheorem{cor}{Corollary}[section]
\theoremstyle{definition}
\newtheorem{example}{Example}[section]

\newcommand{\EE}{\mathbb E}
\newcommand{\FF}{\mathcal F}

\title{\bfseries\color{ink}Sharp entropy bounds and stability for\\union-closed families at small frequencies}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Let a random set take values in a union-closed family of size $N$, and suppose each point has probability at most $p$. We prove that the entropy is at most $h(p)\log_2 N$ for $0\le p\le 1/23$, where $h$ is binary entropy. The bound is sharp. We characterize equality, give a stability estimate for every coordinate order and determine the limiting residual entropy curve on this interval.

The main construction couples two copies sequentially and takes an independent union with further copies. A comparison of normalized Bernoulli divergences controls the cost of using an integral number of copies.

We also prove the sharp bound up to one half under structural hypotheses. A matrix of conditional entropies gives a quadratic threshold in the number of maximal incidence columns. Coupling ordered coordinates by their quantiles replaces chain lengths by logarithms of state counts. Finally we prove closure results for varying output families and a total-price inequality for simultaneous tests of nonemptiness and fullness. The unrestricted half-frequency conjecture remains open.
\end{abstract}
\tableofcontents

\section{The entropy problem}

If every point of a random subset of an $n$-element set has probability at most $p\le 1/2$, subadditivity gives an entropy bound of $nh(p)$. Now suppose all possible values belong to a family $\FF$ of $N$ sets closed under taking unions. The question in \cite[Section 9]{Curve} asks whether one may replace $n$ by the generally smaller number $\log_2 N$. That is, does
\[
 H(X)\le h(p)\log_2 N \tag{1.1}
\]
hold for every such law? Throughout, $H$ and $h$ in a comparison use the same units. The ambient ground set is finite. A row is a member of the family, and a column is the indicator of an element on the rows. We allow zero probability on some rows.

A family satisfying (1.1) for every cap in $[0,1/2]$ will be called sharp. For $N\ge2$ a sharp family has an element in at least half its rows. Indeed if the maximum frequency of a point in the uniform law were $p<1/2$, (1.1) would contradict $H(X)=\log N$. Here and below $\log N$ in an entropy expression uses the entropy base. The sharpness question probes laws far from the uniform law as well. For instance, any subfamily of $\FF$ having all its frequencies at most $p$ then has at most $N^{h(p)/\ln 2}$ rows, using nats. The subfamily need not be closed under unions.

\subsection{An interval independent of the family}

Our first result proves (1.1) for every family when $p\le1/23$. More is true. Fix $0<p\le1/23$. Let $X$ be any random subset with every inclusion probability at most $p$. Choose any order on the coordinates. Write
\[
 r_i=\frac{H(X_i\mid X_{<i})}{h(p)},\qquad
 k=\left\lceil\frac{\ln 2}{-\ln(1-p)}\right\rceil .
\]
There is a joint law of $k$ copies of $X$ whose union $Y$ satisfies
\[
 H(Y)\ge \frac{\ln2}{h(p)}H(X)
       +\frac{\ln2}{2000}\sum_i r_i(1-r_i)             \tag{1.2}
\]
in nats. See Theorem 3.1 and Section 3.6. The order may change the coupling. The left side is at most $\ln N$ whenever the input is supported by $\FF$, independently of that order. Equality in (1.1) at any positive cap in the interval forces the family to consist of all unions of some disjoint nonempty blocks. The law selects those blocks independently at probability $p$.

There is a reason for the precise choice of $k$. On independent bits of frequency $p$, a coordinate of a union of $j$ independent rows has absence probability $(1-p)^j$. To attain (1.1) by this method on the whole cube one needs the union to have full entropy. Even a tiny rounding error in $j$ spoils this requirement. Along the sequence $1-2^{-1/j}$ no rounding is needed. At a general cap we adjust two paths at each step of a chain rule. Their conditional biases can differ, and the paths need not have independent histories. The fourth-degree inequality in Section 3.2 treats the deviations of those biases. The contribution of the remaining paths is estimated by a comparison at fixed mean and entropy.

\subsection{Structural results at large caps}

The second part of the paper gives size and incidence criteria under which (1.1) holds over the full interval. In this paragraph put $L=\log_2 N$. Use $k$ markers, meaning distinguished points such that each other point forces at least one of them. A point forces a marker if every row containing the point contains that marker. Taking one representative of each maximal distinct column under inclusion always works.

Write $h_2$ for entropy in bits, $c=1-h_2(1/4)$ and $\gamma=1-(1+\sqrt5)/4$. Without any restriction on the other points, a sufficient condition is
\[
 L\ge(k+1)(ck+7).
\]
The proof in Section 4 uses a matrix whose entries measure the information visible when two conditional rows are joined. A bound on the number of positive eigenvalues gives a second moment inequality. To improve its leading constant we weight the entropy of the union trace by a random decision to retain the pair. This makes use of the number of rows over each trace separately.

If the nonmarkers can be partitioned into $w$ chains under forcing, write $M_j$ for the number of states on chain $j$. The sufficient condition in Section 5 is
\[
 L\ge k+\frac{w}{2\ln2}+
 \left(\gamma k\sum_{j=1}^w\log_2 M_j\right)^{1/2}.
\]
The union of two states on a chain is their maximum. The entropy of a quantile is an integral over pairs of arguments on which that quantile increases. This identity retains the entropy gained when both quantiles increase. It allows many points of the chain to be handled together. Section 6 gives a weighted variant where no individual marker must be forced.

\subsection{Two forms of closure}

Suppose a row is built in stages. Several input blocks are always available, while the allowable output rows depend on the inputs. The input distribution can then be far from a product distribution even for a uniform choice of the whole row. The following two ways of controlling this dependence lead to distinct statements.
\begin{enumerate}
\item A change of product reference measure can raise the odds of \emph{all} increasing events by a sharp common factor without increasing relative entropy. Section 7 proves this assertion for arbitrary initial laws. One application is closure of sharpness under simultaneous activation by increasing events on nonempty input indicators. Section 8 allows the output coordinates to split as the available choices increase. In particular it covers nested systems of Boolean rings of sets.
\item Give a row mass proportional to the exponential of minus the sum of nonnegative prices on its points. A lower bound on the sum of all prices, in terms of the partition function, implies monotonicity of the maximum entropy divided by binary entropy. Section 9 shows how to preserve this stronger property when many gates can test the same block for nonemptiness or for fullness. The marginal law has two successive tilts, whose costs must be accounted for together.
\end{enumerate}

The structural theorems do not require the frequency cap to be small. They impose conditions on the family, whereas (1.2) concerns arbitrary input laws. None gives (1.1) for every family throughout the entire interval.

\subsection{Relation to earlier work}

Bruhn and Schaudt survey the combinatorial and lattice formulations \cite{BS}. Gilmer's entropy argument \cite{Gilmer} takes independent rows and bounds the information in their union from below. The sharp two-sample comparison and the golden-ratio constant occur in the work of Alweiss, Huang and Sellke, Chase and Lovett, and Sawin \cite{AHS,CL,Sawin}. Sawin's Theorem 2 already gives the small-cap step we shall use. Work on other couplings includes \cite{Sawin,Cambie,Liu}. The conditional independence given past uniforms in Section 5 is related to the auxiliary randomness in \cite{Liu}. In Section 3, by contrast, we require an estimate that is insensitive to the dependence between the pasts of two designated copies.

Boppana's inequality \cite{Boppana} and the higher-power questions of Yuster and Wakhare \cite{Yuster,Wakhare} concern the entropy of a product of scalar probabilities. Ho proved the general power inequality for real exponents \cite{Ho}. A real power does not specify a joint law with prescribed marginals. The choice of a feasible two-bit table is what turns the real exponent used below into a law on random sets. The estimates of Section 2 also give short proofs of the scalar comparisons we use.

For related frequency questions see Das and Wu \cite{DW}. Long studied the entropy remaining when infrequent coordinates are disclosed \cite{Long}. The earlier papers \cite{Ganz,Curve} treat revealing coordinates and exact sizes. In particular \cite{Curve} identifies a limiting curve without computing its values throughout the interval considered here. We use its limit theorem only for the interpretation of the sharp bound in Section 3.7.

Two sets of notes produced under the direction of Peilin Larry Zhong \cite{ZL,ZF} suggested the pair estimate on marker traces and the distinction between two weighted inequalities. Those notes include claims about frequent elements in lattices and the behavior of prices under activation. We give the pair argument and all the price inequalities needed here. Our use of the notes does not depend on a verification of their other claims.

\section{Entropy of an independent reserve}

Use natural logarithms in Sections 2 and 3. Write $L=\ln 2$,
\[
 h(v)=-v\ln v-(1-v)\ln(1-v), \qquad \tau(v)=-\ln(1-v).
\]
For general entropy conventions see \cite{CT}. We use the continuous convention for $0\ln0$. For $0<b<1$ write $K(v\Vert b)$ for Bernoulli relative entropy. Its useful form here is
\[
 K(v\Vert b)=h(b)+(v-b)h'(b)-h(v).
\]
All random variables used to specify sets have finite state spaces. Uniform auxiliary variables on $(0,1)$ can equivalently be replaced by finite random choices when generating these sets.

\subsection{Keeping two statistics of a conditional probability}

Let $V\in[0,1]$ have mean $x>0$ and mean entropy $D=\EE h(V)$. There is a unique $b\in[x,1]$ such that
\[
 D=xh(b)/b.
\]
Indeed $D\le h(x)$ by concavity and $(h(v)/v)'=-\tau(v)/v^2$. The random variable equal to $b$ with probability $x/b$ and zero otherwise therefore has the same two statistics. Among all such laws it minimizes an entire collection of expectations.

\begin{lemma}\label{replacement}
For any $t\in[0,1]$,
\[
 \EE h(tV)\ge (x/b)h(tb).
\]
If $0<t<1$, equality requires $V\in\{0,b\}$ almost surely. For independent variables $V_j$ with parameters $x_j,b_j$ and any independent $T\in[0,1]$,
\[
 \EE h\left(T\prod_{j=1}^m V_j\right)
 \ge \left(\prod_{j=1}^m x_j/b_j\right)
       \EE h\left(T\prod_{j=1}^m b_j\right).
\]
\end{lemma}
\begin{proof}
The cases $t=0,1$ are immediate. On $0<v<1$,
\[
 \frac{(h(tv)/v)'}{(h(v)/v)'}=\frac{\tau(tv)}{\tau(v)}.
\]
The ratio on the right is a weighted average of $t(1-s)/(1-ts)$ for $0<s<v$, with weight $1/(1-s)$. It decreases strictly as $v$ increases. Since the denominator coordinate $h(v)/v$ decreases, this gives strict convexity of $h(tv)/v$ as a function of $h(v)/v$. Continuity extends the comparison to $v=1$.

Reweight the law by $V/x$. The reweighted mean of $h(V)/V$ is $D/x=h(b)/b$, with the atom at zero removed. Jensen's inequality proves the first claim, including its equality condition. Apply this one variable at a time with all other factors held fixed. Each replacement is independent of the other factors, giving the product estimate.
\end{proof}

It matters that the terms being replaced are independent. Even if the next steps along two paths are sampled independently given their histories, the conditional probabilities can depend on the earlier coupled steps. In Section 3 only the reserve of independent paths is subjected to this replacement.

\subsection{The slope of the power comparison}

\begin{lemma}\label{deriv}
For $j\ge1$ and $0<s<1$, put
\[
 \psi_j(s)=\frac{h(s^j)}{s^{j-1}h(s)},\qquad
 U(s)=\frac{\ln s\ln(1-s)}{h(s)} .
\]
Then
\[
 \frac{d\ln\psi_j}{d\ln s}=
 \frac{U(s)-U(s^j)}{\ln(1/s)} .
\]
For $j>1$ the unique minimum occurs at the solution $s_j$ of $s_j^j=1-s_j$. Its value is $s_j^{1-j}$.
\end{lemma}
\begin{proof}
Substitute $s h'(s)=h(s)-\tau(s)$ in the logarithmic derivative. Moreover
\[
 \frac1{U(s)}=\int_0^1\left(s^t+(1-s)^t\right)\,dt.
\]
The right hand side is strictly concave and symmetric about $1/2$. Thus $U$ increases strictly with distance from $1/2$. Below $s_j$ we have $s^j<s$ and $s^j<1-s$, so the derivative is negative. Above $s_j$ it is positive. Equality of the two binary entropies at $s_j$ gives the value.
\end{proof}

Taking $j=2$ gives the golden-ratio inequality. The minimum for general real $j$ agrees with \cite{Ho} after the change of variable $\alpha=s_j^{j-1}$. The derivative, rather than only the minimum, allows a gain to be integrated over an interval in Section 3.

\subsection{Consequences for independent rows}

Order the ground set and write $V$ for the conditional absence probability of coordinate $i$ given all earlier bits of $X$. For independent copies the corresponding variables are independent copies of $V$. The union history is a function of the separate histories. Consequently the union entropy increment is at least the mean entropy obtained after conditioning on all those histories. With $m$ independent copies and $D>0$ the ratio of this increment to $D$ is at least
\[
 \frac{(x/b)^m h(b^m)}{x h(b)/b}=x^{m-1}\psi_m(b).
\]
Steps with $D=0$ require no lower estimate. In this argument $x$ is the unconditional absence probability, while $b$ depends on the filtration.

\begin{lemma}\label{gold}
If all frequencies are at most $p$ and $X'$ is an independent copy, then
\[
 H(X\cup X')\ge \varphi(1-p)H(X),\qquad
 \varphi=(1+\sqrt5)/2 .
\]
In fact, the factor at bit $i$ may use its own inclusion frequency in place of $p$.
\end{lemma}
\begin{proof}
Apply the ratio estimate for $m=2$ and use $s_2=1/\varphi$.
\end{proof}

\begin{lemma}\label{small}
Under the same assumptions, when $0<p\le1-1/\varphi$ one has
\[
 \frac{H(X\cup X')}{h(2p-p^2)}\ge \frac{H(X)}{h(p)}.
\]
For a union-closed family it suffices to prove (1.1) for $1/4\le p<1/2$ in order to obtain it at all caps.
\end{lemma}
\begin{proof}
As $b\ge x\ge1-p\ge s_2$, the ratio is at least
$(1-p)\psi_2(1-p)=h(2p-p^2)/h(p)$.
When $p<1/4$, independence gives a new cap $2p-p^2<7/16$. Iterate as long as the current cap is below a quarter. Each iteration squares its complement, so finitely many suffice. At zero all points are absent and at one half use the support bound.
\end{proof}

\begin{prop}\label{integer}
For every integer $m\ge2$, at $p=1-2^{-1/m}$ the union of $m$ independent copies has entropy at least $LH(X)/h(p)$.
\end{prop}
\begin{proof}
Here $(1-p)^m=1/2>p$. Thus $1-p>s_m$, so the ratio at each positive increment is at least $(1-p)^{m-1}\psi_m(1-p)=L/h(p)$.
\end{proof}

These independent-copy conclusions are invariant under a change of entropy units. The estimate for the next lemma uses nats. We give its elementary proof to specify the normalization exactly.

\subsection{A quadratic bound at the comparison point}

\begin{lemma}\label{quadratic}
For $1/2<b<1$ and $0\le v\le1$,
\[
 K(v\Vert b)\ge
 \frac{\ln(b/(1-b))}{2b-1}(v-b)^2 .
\]
\end{lemma}
\begin{proof}
Put $a=\ln(b/(1-b))/(2b-1)$ and subtract the proposed lower bound from $K$. The resulting function has value and derivative zero at both $b$ and $1-b$, directly by substitution. Its second derivative is $1/[v(1-v)]-2a$, with at most two zeros on $(0,1)$. Rolle's theorem gives a third zero of the first derivative strictly between the two specified ones and excludes any others. The first derivative tends to minus infinity at zero and plus infinity at one. It must change sign at each of its three roots, since otherwise the second derivative would vanish also at that root as well as between successive roots. Both local minima therefore have value zero. Take limits at the endpoints.
\end{proof}

The bound is exact at a second point far below $b$ when $b$ is close to one. Near $b$ the curvature can be substantially larger. We next use two lower bounds simultaneously, one on the displacement itself and one on the displacement after squaring.

\section{The sharp union entropy law through cap 1/23}\label{sec:cap}

Write $h$ for binary entropy in nats and $L=\ln2$.

\textbf{Theorem 3.1.} Let $0<p\le1/23$. For any random subset $X$ of a finite ground set with every inclusion probability at most $p$, there is a coupling of

\[
k=\left\lceil\frac{\ln 2}{-\ln(1-p)}\right\rceil
\]

copies whose union $Y$ has $H(Y)\ge L H(X)/h(p)$. Consequently for every finite union-closed family of size $N$ supporting $X$,

\[
H(X)\le h(p)\log_2 N.
\]

The law at zero is immediate. There are no requirements on dimension, trace counts or density. The upper endpoint of the full question is $1/2$.

A fourth-degree lower bound for binary divergence controls the large powers. Retaining the linear part of the entropy tangent pays for fluctuations of the two paths, even with arbitrary dependence between their pasts. The same divergence comparison removes a loss for the shared threshold.

\subsection{Reduction at one coordinate}

Fix any order. Write
\[
a=1-p,\quad \ell=-\ln a<0.04446,\quad
\lambda=L/\ell,\quad n=k-2,\quad d=\lambda-n\in(1,2].
\]
In one copy let $V$ be the conditional probability of absence of the next point given the past, $x=\mathbb E V\ge a$ and $D=\mathbb E h(V)$. When $D=0$ there is no entropy to recover at this step. Otherwise choose $b\in[x,1)$ by $D=x h(b)/b$, possible by concavity and strict decrease of $h(b)/b$. Set
\[
\Delta=b-x,\qquad y=\frac{\ln(b/a)}{\ell}\in[0,1),\qquad u=b^n,\qquad z=b^\lambda=2^{y-1}.
\]

Couple the first two paths sequentially, using their own conditional absence probabilities $V_1,V_2$ given their respective histories. We can prescribe the chance $C$ of joint absence, conditional on both histories, anywhere in
\[
[(V_1+V_2-1)_+,\ \min(V_1,V_2)] .
\]
Use the unique two-bit table with those marginals and that joint absence probability. The other $n$ paths are independent copies, independent also of the pair. At zero increments use any valid table. These prescriptions preserve every path law by induction.

Conditioning on all pasts lower bounds the entropy increment of the union by
\[
\mathbb E h(C V_3\cdots V_k)\ge (x/b)^n\mathbb E h(u C). \tag{3.1}
\]
For the inequality replace each independent reserve variable by a variable equal to $b$ with probability $x/b$ and zero otherwise. This can only lower the expression by Lemma~\ref{replacement}. Indeed $h(tv)/v$ is convex as a function of $h(v)/v$ for fixed $0\le t\le1$ and Jensen applies after biasing by $V/x$.

For Bernoulli divergence $K(v\Vert b)$ and $\tau(v)=-\ln(1-v)$, expansion gives
\[
\mathbb E K(V\Vert b)=\Delta\tau(b)/b .
\]

\subsection{A fourth-degree divergence bound}

Write $J_b(v)=K(v\Vert b)/\tau(b)$. For each $0\le r\le1$, $J_b(br)$ is increasing in $b$. Indeed
\[
K(br\Vert b)=b\int_r^1\frac{1-r/s}{1-bs}\,ds .
\]
Dividing by the same formula for $r=0$ gives the expectation of $(1-r/s)_+$ under density proportional to $(1-bs)^{-1}$. Increasing $b$ reweights by an increasing function, proving the claim by nonnegative covariance.

For $b\ge b_0=22/23$ we have
\[
J_b(v)\ge0.98(1-v/b)^2,\qquad
J_b(br)\ge0.4(1-r^2)^2\quad(0\le r\le1). \tag{3.2}
\]
The first inequality holds for all $v$ by the quadratic lower bound for $K(v\Vert b)$ with coefficient $\ln(b/(1-b))/(2b-1)$ from Lemma~\ref{quadratic}. Use $b^2\ge2b-1$ and $-\ln b\le0.02\tau(b)$.

For the second inequality it suffices to work at $b_0$. Both sides agree to first order at $r=1$. Comparing second derivatives reduces the proof to
\[
1.6 r(1-b_0r)(3r^2-1)\le b_0/\tau(b_0).
\]
Where the product $P(r)=r(1-b_0r)(3r^2-1)$ is positive, its logarithm is concave by factorization. At $r=0.86$ we have $P<0.1861$ and $0<(\ln P)'<0.02$ by substitution. Thus $P(r)<0.1861e^{0.0028}<0.187$, as required since $b_0/\tau(b_0)>0.30$.

\subsection{The gain from the reserve}

For real $j\ge1$ set $\psi_j(s)=h(s^j)/(s^{j-1}h(s))$ and $U(s)=\ln s\ln(1-s)/h(s)$. As in Lemma~\ref{deriv},
\[
\frac{d\ln\psi_j(s)}{d\ln s}=\frac{U(s)-U(s^j)}{\ln(1/s)}.
\]
This identity follows by differentiation. Since $1/U(s)=\int_0^1(s^t+(1-s)^t)\,dt$, $U$ is increasing on $[1/2,1)$. For $j=n,\lambda$ and $a\le s\le b$ we have $1/2\le s^j\le s$. Hence, whenever $U(s)-U(s^j)\ge g$ on the interval,
\[
\ln\frac{\psi_j(b)}{\psi_j(a)}\ge g\ln\frac1{1-y}. \tag{3.3}
\]
These gains also add over subintervals in $y$ by integration.

Here are bounds for (3.3) that hold simultaneously for both exponents, since $s^\lambda\le s^n$. In the table $t=\ln(s/a)/\ell$.
\[
\begin{array}{c|cc|cc|c}
t&s\ge&s^n\le &U(s)>&U(s^n)<&g\\\hline
{}[0,0.20]&22/23&0.62&0.779&0.698&0.081\\
{}[0.20,0.35]&0.965&0.676&0.787&0.703&0.084\\
{}[0.35,0.43]&0.971&0.712&0.792&0.707&0.085\\
{}[0.43,0.70]&0.974&0.835&0.795&0.732&0.063\\
{}[0.70,0.82]&0.986&0.898&0.81&0.75&0.06
\end{array}
\]
Use $s\ge b_0^{1-t}$ and $s^n\le (1/(2b_0^2))^{1-t}$. All terminating decimals are rational bounds. For clarity, these and subsequent logarithmic comparisons follow by reducing arguments by powers of two to $1\le T\le2$ and using
\[
0\le\ln T-2\sum_{i=0}^{7}\frac{w^{2i+1}}{2i+1}
\le\frac{2w^{17}}{17(1-w^2)},\qquad w=(T-1)/(T+1).
\]
In particular $0.6931<L<0.6932$ and $3.135<\ln23<3.136$.

\subsection{The power coupling at small displacements}

For $0\le y\le0.43$ choose
\[
C=\min\{V_1,V_2,(V_1^d+V_2^d)/2\}.
\]
This is feasible since $v^d\ge v^2\ge2v-1$. Put $\delta=\Delta/b\le\ell y$. From (3.2) and $\mathbb E J_b(V)=\delta$ we have
\[
\mathbb E(V/b)^2\le1-(2-1/0.98)\delta.
\]
Interpolating the powers $1,2$ by the weighted arithmetic-geometric mean gives $\mathbb E C/b^d\le\mathbb E(V/b)^d\le1-0.979\delta$.

Set
\[
M=\max\{2/0.98,\min(d^2/0.98,2.5)\}.
\]
We claim
\[
K(uC\Vert z)\le \frac{M\tau(z)}{2}\left[J_b(V_1)+J_b(V_2)\right]. \tag{3.4}
\]
Here $1/2\le z\le2^{-0.57}<0.674$ and $u\le0.712$. For $0\le t\le z$,
\[
K(t\Vert z)\le\tau(z)(1-t/z)^2.
\]
Indeed $K(t\Vert z)/(t-z)^2$ is convex by the integral Taylor remainder since $1/(t(1-t))$ is convex. After multiplication by $z^2$ the endpoint values are $\tau(z)$ and $z/(2(1-z))\le\tau(z)$. The latter comparison follows at $0.674$ and hence below it down to $1/2$ by differentiation.

If the minimum is an individual $v=V_i$ with $u v\le z$, then $1-v/b^d\le1-v/b$, so (3.2) proves (3.4). Otherwise it suffices by convexity to show
\[
K(u v^d\Vert z)\le M\tau(z) J_b(v).
\]
Indeed when the individual minimum is above $b^d$, the power average is at least as large and divergence is increasing there.
For $v=br\le b$, apply $1-r^d\le\min(d(1-r),1-r^2)$ and both bounds of (3.2). For $v\ge b$, the second derivative gives
\[
K(u v^d\Vert z)\le 2.5 u^2 d^2(v-b)^2,\qquad
K(v\Vert b)\ge (v-b)^2/[2(1-b)] .
\]
The first estimate uses $1/2\le z\le u v^d\le0.712$. Since $2(1-b)\tau(b)\le 2\ln(23)/23$, the ratio $K(u v^d\Vert z)/(\tau(z)J_b(v))$ for $v>b$ is at most $0.51d^2\le M$. This completes (3.4).

Put $A=z\ln(z/(1-z))=\tau(z)-h(z)$. Keeping the linear term in the tangent formula yields
\[
\begin{aligned}
\mathbb E h(uC)&=h(z)+A(1-\mathbb E C/b^d)-\mathbb E K(uC\Vert z)\\
&\ge h(z)(1-\eta),\qquad
\eta=\left(M+(M-0.979)A/h(z)\right)\delta.
\end{aligned}
\]
The function $A/h(z)$ is convex in $y$ as a product of nonnegative increasing convex factors $z$, $\ln z-\ln(1-z)$ and $1/h(z)$. It vanishes at zero and is less than $0.79$ at $0.43$. Hence
\[
\eta\le B\ell y,\qquad B=M+(M-0.979)0.79 y/0.43.
\]
In particular $\eta<0.071$, so $-\ln(1-\eta)\le1.04\eta$ by the log series.

The reference ratio is
\[
\frac{(x/b)^n h(z)}{LD/h(p)}
=(x/a)^{n-1}(b/a)^d\frac{\psi_\lambda(b)}{\psi_\lambda(a)}.
\]
By (3.3) the logarithm of this ratio is at least $d\ell y+0.081\ln(1/(1-y))$. It exceeds the loss by at least $0.001y$. To check this, put $Q=1+y/2+y^2/3$. We have
\[
d+1.82Q-1.04B>0.03 .
\]
For fixed $y$ the minimum over $d$ occurs at $1$ or $\sqrt{2.45}$, by monotonicity on the constant parts of $M$ and concavity between them. In both cases the left side decreases through $y=0.43$, where substitution gives the claim using $\sqrt{2.45}>1.565$. Now use $0.081>1.82(0.04446)$ and
\[
0.081 Q-(1.04 B-d)\ell\ge0.081 Q-(1.04B-d)0.04446>0.001 .
\]

\subsection{The shared threshold at larger displacements}

For $0.43\le y<1$ take $C=\min(V_1,V_2)$, realized by a fresh shared uniform threshold. For $v=br\le b$, $uv$ lies between $r/2$ and $u$. At the lower endpoint, Section 3.2 gives
\[
h(r/2)=L(1-J_{1/2}(r/2))\ge L(1-J_b(v)).
\]
By concavity $h(uv)\ge h(u)(1-J_b(v))$. This holds also for $v\ge b$, since $uv\ge ub\ge1/2$. Thus
\[
\mathbb E h(uC)\ge h(u)(1-2\Delta/b).
\]
The relevant ratio is
\[
\frac{(x/b)^n h(u)}{LD/h(p)}
=(x/a)^{n-1}\frac{h(a^n)}L\frac{\psi_n(b)}{\psi_n(a)}.
\]
The fixed loss $-\ln(h(a^n)/L)$ is less than $0.0064$ since $1/2\le a^n\le1/(2b_0^2)$. The other loss is at most $f(y)=-\ln(1-0.08892 y)$, with $f(0.43)<0.0391$, $f(1)<0.094$ and $f'<0.098$.

At $y=0.43$ the log gain from (3.3) is at least
\[
0.081\ln(1/0.80)+0.084\ln(0.80/0.65)+0.085\ln(0.65/0.57)>0.0465.
\]
Its derivative is at least $0.06/0.57>0.098$ through $0.82$. There the gain has increased by at least $0.06\ln(0.57/0.18)>0.068$ and it is nondecreasing thereafter. Thus the logarithmic surplus in this range is at least $0.0009$.

In both ranges (3.1) gives conditional entropy at least $LD/h(p)$. Summing proves the coupling theorem. Union closure places the union on at most $N$ rows. Independent Bernoulli choices on a Boolean cube attain the bound. The unrestricted entropy problem of \cite{Curve} remains open.

\subsection{Stability and equality}

For every prescribed coordinate order, put $r_i=H(X_i\mid X_{<i})/h(p)$. The coupling just constructed satisfies
\[
H(Y)\ge \frac{L}{h(p)}H(X)+\frac{L}{2000}\sum_i r_i(1-r_i).
\]
Indeed, at a step with $D>0$ the logarithmic surplus over $LD/h(p)$ is at least $0.0009y$ by Sections 3.4 and 3.5. Also
\[
r_i=\frac{x h(b)}{b h(a)}
\ge \frac ab\frac{1-b}{1-a}\ge e^{-\ell y}(1-y),
\]
by concavity of $h$ and of $t\mapsto 1-e^{-t}$. Hence $1-r_i\le(1+\ell)y$. Exponentiating the surplus and using $e^t\ge1+t$ proves the stated estimate, with zero increments automatic.

Equality in the sharp law at a positive cap in this range therefore forces each increment, in every order, to be zero or $h(p)$. Every coordinate of positive frequency has frequency $p$ by putting it first. Choose a maximal collection of mutually independent such bits. Every other positive-frequency bit is determined by the collection, because a full increment would mean independence. Choose a minimal determining subcollection. It is nonempty. Omitting any one of its bits leaves the output bit independent of the rest, since its conditional entropy is then positive and hence full. For every fixed setting of those remaining bits, the deterministic function of the omitted Bernoulli bit must still have mean $p$. Since $0<p<1/2$, that function is the identity. Thus the output bit is a copy of a single chosen bit.

Consequently the support consists of all unions of disjoint nonempty blocks with independent block choices of probability $p$, up to unused points. If there are $j$ blocks the entropy is $jh(p)$, forcing $N=2^j$, so there are no additional rows. This includes the empty collection of blocks. Conversely these examples give equality.

\subsection{The residual entropy curve at finite sizes}

Choose a row $X$ uniformly from a union-closed family of $m\ge2$ rows. Write $T$ for the set of all points with frequencies at most $p$. If $Z=X\cap T$, the entropy left after revealing these columns is
\[
 H(X\mid Z)=\ln m-H(Z).
\]
Denote the minimum over families of $H(X\mid Z)/\ln m$ by $R_m(p)$. Merging equal columns and deleting unused ones shows this is a finite minimization up to relabeling. The following gives a uniform quantitative version of the small-frequency part of the limit in \cite[Theorem 1.1]{Curve}.

\begin{cor}\label{residual}
For $0\le p\le1/23$ one has
\[
 0\le R_m(p)-\left(1-\frac{h(p)}{\ln2}\right)
 \le C\frac{\ln(2+\ln m)}{\ln m}
\]
for an absolute constant $C$. The first inequality is strict for $p>0$. Consequently the limiting curve is exactly $1-h(p)/\ln2$ on this interval, also under the separating and growing ground-set allowance in \cite[Theorem 1.1]{Curve}.
\end{cor}
\begin{proof}
The projection is supported on a union-closed family of size $N\le m$. Theorem 3.1 applies to $Z$. For positive $p$, equality would require $N=m$, hence all projected rows would have probability $1/m$. Section 3.6 would force a nontrivial uniform cube with block frequencies $p<1/2$, which is impossible.

Here is an explicit upper estimate, using the integer lift from \cite[Theorem 2.1]{Curve}. We give the construction since the small cap can depend on the prescribed size. Set $a=\log_2 m$ and $n=\lfloor a-\log_2 a\rfloor$. Assume $n\ge 24$, increasing the absolute constant to cover smaller sizes. Then $2^n/m\le 1/a\le1/n$. If $p\le 2/n$, use $R_m(p)\le1$ and $h(p)\le p\ln(e/p)$.

Otherwise put $j=\lfloor np-1\rfloor\ge1$. Start with one copy of every subset of $[n]$. Put $B=\binom nj$ and add $\lfloor(m-2^n)/B\rfloor$ copies of the entire layer of size $j$. Fill the remaining positions with empty sets. All frequencies are at most
\[
 \frac{2^{n-1}}m+\frac jn\le p.
\]
The law of the old row has entropy at least $(1-2/n)\ln B$ by concavity, since at most $2^n+B$ positions lie outside the added layers. Now
\[
 \ln B\ge nh(j/n)-\ln(n+1).
\]
Indeed the atom at $j$ is a mode of the binomial distribution of mean $j$ and hence has probability at least $1/(n+1)$. As $1/n\le j/n\le p$ and $p-j/n<2/n$, the entropy change from $j/n$ to $p$ is at most $2\ln n/n$ by differentiation. Thus the entropy is at least $a h(p)-O(\ln a)$ uniformly.

To realize the integer weights by distinct rows, give each old row $A$ of multiplicity $b_A$ a private block of $b_A-1$ new points. Each of its copies contains all the other private blocks and a different initial segment of its own. Copies over the same old row are nested. Copies over different rows have union containing all blocks, which is an allowed copy over the union. This gives $m$ rows and reveals at least the old coordinates, proving the upper estimate. For the final assertion use the restricted limit theorem in \cite{Curve} and the fact that the supremum of $H(X)/\ln N$ is attained on a single bit.
\end{proof}

\subsection{What near equality controls}

Suppose in (1.1) that the deficit $h(p)\log_2 N-H(X)$ is $\eta$, in nats. For every order and every $0<\epsilon\le1/2$ the number of positions with $r_i\in[\epsilon,1-\epsilon]$ is at most
\[
 \frac{2000\eta}{h(p)\epsilon(1-\epsilon)}.
\]
Indeed each such position uses at least $\epsilon(1-\epsilon)$ in the sum in (1.2), and $H(Y)\le\ln N$. In particular, if a sequence of laws at a fixed positive cap in our interval has deficit $o(\ln N)$, only $o(\ln N)$ steps have normalized entropy in any fixed compact subinterval of $(0,1)$. This conclusion concerns the entropy increments. It gives no estimate of the edit distance to a family of disjoint blocks.

\begin{prop}[A set of approximately independent coordinates]
For each order there is a subset $I$ of coordinates for which, writing $Q_I$ for the product law with common bias $p$,
\[
 D(P_{X_I}\Vert Q_I)+H(X\mid X_I)\le4000\eta.
\]
There is a deterministic map $g$ from the cube on $I$ to the family such that the total variation distance between the law of $X$ and the image of $Q_I$ under $g$ is at most
\[
 \sqrt{2000\eta}+4000\eta.
\]
\end{prop}
\begin{proof}
Take the increments with $r_i\ge1/2$. The cross entropy of their joint law against $Q_I$ is at most $|I|h(p)$, because the contribution of a point of probability $q$ is $-\ln(1-p)+q\ln((1-p)/p)$, increasing in $q$. Conditioning only on earlier selected bits gives $H(X_I)\ge h(p)\sum_{i\in I}r_i$. Conditioning on all selected bits and earlier omitted bits gives $H(X\mid X_I)\le h(p)\sum_{i\notin I}r_i$. Hence the sum in question is bounded by
\[
 h(p)\sum_i\min(r_i,1-r_i)\le2h(p)\sum_i r_i(1-r_i)
 \le 4000\eta.
\]
For each positive-mass selected pattern choose a most likely completion, using any fixed row for other patterns. A law of entropy $a$ has largest atom at least $e^{-a}$, so the conditional error probability is at most $a$. Averaging gives a coupling error of at most $H(X\mid X_I)$. Finally total variation contracts under $g$, and Pinsker's inequality in nats gives the square-root term. For the latter inequality, grouping according to the points where the first law exceeds the second reduces it to the binary case, in which $K''(v\Vert b)=1/(v(1-v))\ge4$ in the first variable.
\end{proof}

The decoder may depend on the law. It need not respect unions. Thus the estimate does not give a stability theorem for the entire incidence pattern of the ambient family.

\section{A quadratic size bound for the sharp law with few maximal columns}\label{sec:spec}

Use bits throughout. Write $h$ for binary entropy, $\varphi=(1+\sqrt5)/2$ and $c=1-h(1/4)=\tfrac34\log_2 3-1$. Let $\mathcal F$ be a finite union-closed family of $N\ge2$ sets and $L=\log_2 N$. Discard unused points. Choose $k\ge1$ markers such that every other point \textbf{forces} one marker, meaning that every row containing that point contains the marker. One may take one representative of each distinct inclusion-maximal incidence column.

\textbf{Theorem 4.1.} Write $K$ for the number of distinct marker traces, $d=\log_2 K$ and $r=\min(k+1,K)$. If either

\[
L\ge rd \qquad\text{or}\qquad L\ge(k+1)(ck+7),
\]

then for every random row $X$ with marker probabilities at most $p\le1/2$,

\[
H(X)\le h(p)L.
\]

Some marker therefore occurs in at least half the rows. No empty-row assumption is needed. The second threshold has leading coefficient $c<1/5$. The first can be smaller when there are few distinct traces.

\textbf{Corollary.} For a finite lattice use the number of maximal join-irreducibles for $k$ on the family of missing join-irreducibles. Under either size condition some maximal join-irreducible lies below at most half the elements.

Indeed every element is determined by the join-irreducibles below it. Those missing from a meet form the union of the two missing sets. A missing join-irreducible forces every maximal one above it. 

We use a pair inequality from the work directed by Peilin Larry Zhong \cite{ZL}. The threshold there for a frequent point is $(4k+6)k$ on the logarithmic scale. For a different parameter in the lattice approach see Fang \cite{Fang}. Here we count positive eigenvalues and retain the entropy of the union trace.

\subsection{A matrix from two conditional rows}

Assign each nonmarker to one marker it forces. Let $S$ be the marker trace of $X$, with law $\pi$. For each trace $s$ of positive probability take the conditional entropy of each nonmarker bit given its predecessors in a fixed order under the law given $S=s$. Sum these increments by assigned marker to give a nonnegative vector $m_s$ supported on $s$. Thus

\[
\sum_i m_s(i)=H(X\mid S=s),\qquad
\mathbb E\sum_i m_S(i)=W=H(X)-H(S).
\]

For traces $s,t$ put

\[
b_{st}=\sum_{i\notin t}m_s(i)+\sum_{i\notin s}m_t(i),\qquad
0\le b_{st}\le\log_2 n_{s\cup t}\le L,
\]

where $n_u$ counts all rows with trace $u$. For the middle inequality take independent rows conditioned on the two traces. In their union the first row is visible on nonmarkers assigned outside $t$, and symmetrically for the second. These projections are independent and any overlap is identically zero. Each projection has entropy at least the sum of its retained increments by conditioning on fewer predecessors. The whole union lies above the specified trace.

Put $e_{st}=1-b_{st}/L$. This matrix has diagonal one, entries in $[0,1]$ and at most $r$ positive eigenvalues. Indeed with $A$ having rows $m_s$ and $B$ having rows $\mathbf1_{s^c}$, the matrix is

\[
\mathbf1\mathbf1^\top-(AB^\top+BA^\top)/L.
\]

Its quadratic form vanishes on the subspace perpendicular to $\mathbf1$ and to the columns of $A$. By the variational principle for symmetric matrices \cite{HJ}, the same positive-index bound holds after multiplying rows and columns by $\sqrt{\pi(s)}$ and $\sqrt{\pi(t)}$. The resulting symmetric matrix has trace one, so Cauchy--Schwarz on the positive eigenvalues bounds the sum of squares of all eigenvalues below by $1/r$. For $T$ an independent copy of $S$ this says

\[
1/r\le\mathbb E e_{ST}^2\le\epsilon:=\mathbb E e_{ST}\le 1-2(1-p)W/L. \tag{4.1}
\]

The last step uses independence and the marker caps. This bound uses no uniformity within traces.

\subsection{Independent unions}

For $U=S\cup T$ we have

\[
H(S)-H(U)\le ck. \tag{4.2}
\]

At one coordinate let $V$ be the probability of absence given preceding bits, $x=\mathbb E V\ge1/2$, $D=\mathbb E h(V)$. Conditioning on both pasts bounds the union increment below by $\mathbb E h(VV')$ for an independent copy $V'$. By Lemma~\ref{replacement}, choose $z\in[x,1]$ with $D=xh(z)/z$. The lower bound is at least $x^2 h(z^2)/z^2$.

For $z\ge1/\varphi$ the ratio $h(z^2)/(zh(z))$ is nondecreasing by the derivative formula in Lemma~\ref{deriv}, since $1-z\le z^2\le z$. Its initial value is $\varphi$. For $x\le z\le1/\varphi$ the function $G(z)=xh(z)/z-x^2h(z^2)/z^2$ is nonincreasing. With $\tau(z)=-\log_2(1-z)$ its derivative is

\[
\frac{x}{z^2}\left[-\tau(z)+\frac{2x}{z}\tau(z^2)\right]\le0
\]

since $(1-z^2)^2\ge1-z$. For $z\ge1/\varphi$ the positive part of $G$ is nonincreasing as the product of $xh(z)/z$ and the positive part of $1-xh(z^2)/(zh(z))$. Continuity covers zero entropy. Thus the loss is at most $[h(x)-h(x^2)]_+$, bounded by $c$ since on $[1/2,1/\varphi]$ the first term decreases and the second increases, and above this interval the difference is nonpositive. Summing proves (4.2).

If all probabilities are at most $0<p\le1/4$, each union increment is at least $h(2p-p^2)/h(p)$ times the corresponding original increment. Indeed $x\ge1-p$ and $x h(z^2)/(zh(z))\ge h((1-p)^2)/h(1-p)$. Apply this to the full row, since the marker cap also bounds nonmarkers. Taking independent unions replaces $p$ by $2p-p^2$ and cannot decrease entropy divided by binary entropy of the cap. Iteration from below $1/4$ reaches $[1/4,7/16]$ since the absence bound is squared at each step. At zero any admissible row is empty almost surely.

\subsection{Keeping the entropy of the union trace}

Suppose there is a violation. We may take $1/4\le p<1/2$. Write $t=1-2p$. Concavity between $1/4$ and $1/2$ and $h(1/4)>4/5$ give

\[
(1+t)h(p)\ge(1+t)(1-2t/5)\ge1+2t/5.
\]

The estimate at $1/4$ uses $3^5<2^8$. Thus (4.1) and $W>h(p)L-H(S)$ give

\[
L/r\le L\epsilon < (1+t)H(S)-2tL/5. \tag{4.3}
\]

If $L\ge rd$ and $r\ge3$ this is impossible because $H(S)\le d$. If $r\le2$, there are at most two traces. The top trace contains all markers, so a cap below half requires the other trace to be empty. Its only row is the empty set. Writing $v\le p$ for the top probability gives $H(X)\le h(v)+v\log_2(N-1)$. Use $v\le h(v)/2$ and $2\sqrt{N-1}\le N$. This proves the first threshold.

For the second threshold write $\nu(u)=n_u/N$. After sampling $S,T$, keep the pair with conditional probability $1-e_{ST}$. Denote the keep bit by $J$. Since $L e_{ST}\ge-\log_2\nu(U)$, cross entropy under the retained law gives

\[
\begin{aligned}
L(\epsilon-1/r)
&\ge L\mathbb E[e_{ST}(1-e_{ST})]\\
&\ge \Pr(J=1)H(U\mid J=1)\\
&\ge H(U)-1-\epsilon k .
\end{aligned}
\]

The last line uses the entropy of the keep bit and at most $k$ bits for the discarded union. A zero-probability branch contributes zero. Combining this with (4.2) and (4.3) yields

\[
L/r< ck+1+\epsilon k+t(k-2L/5).
\]

Now $L\ge(k+1)(ck+7)$ implies $L\ge7k$, so (4.3) gives $\epsilon<k/L$ and the last term is nonpositive. Moreover $c>1/6$ by $3^9>2^{14}$, so $\epsilon k<1/c<6$. We obtain $L/r<ck+7$, a contradiction. This proves Theorem 4.1.

\subsection{Counting only moderately frequent markers}

\textbf{Theorem 4.2.} Fix $0\le a<1-1/\varphi$. For the uniform row, retain only the $k$ markers with probabilities above $a$, allowing the original marker set to be arbitrarily large. With $\gamma=\varphi(1-a)-1$, a sufficient condition for a point of frequency at least half is

\[
L\ge (k+1)k(1+c/\gamma).
\]

At $a=19/50$ the simpler condition $L\ge65k(k+1)$ suffices, compared with $5100k(k+1)$ in \cite{ZL}. Indeed $\varphi>809/500$ by squaring, giving $\gamma>79/25000$, and $c<1/5$, so $c/\gamma<5000/79<64$.

\textbf{Proof.} Suppose every frequency is less than half. Let $S$ be the retained trace. Call the nonmarkers assigned to a retained marker bound. The remaining points, including the unretained markers, are free and have probabilities at most $a$. Expose the row in the order retained trace, bound points, free points. Let $W$ and $V$ be the sums of the conditional entropy increments on the bound and free points, respectively. Then $L=H(S)+W+V$.

Apply the matrix argument just to the bound points. Their visible projections in a union still have entropy at most $L$, and (4.1) gives $W\le(1-1/(k+1))L$. This includes $k=0$ with $W=0$.

For the independent union, the trace contributes at least $H(S)-ck$. At each bound point, conditioning on both input pasts, the bit of one row survives whenever the other row lacks the corresponding marker. The two one-sided gains may be added since when both lack it the bit has zero entropy. Independence and the half cap therefore give at least $W$ in total. At a free point with absence probability $x\ge1-a$, Section 4.2 bounds the union increment below by $\varphi x$ times its original increment since $z\ge x\ge1/\varphi$. Conditioning on both pasts only lowers the estimate. Thus

\[
L\ge H(X\cup X')\ge H(S)-ck+W+(1+\gamma)V.
\]

Consequently $\gamma V\le ck$. For $k=0$ this forces $L=0$, impossible. For $k>0$ we have $H(S)<k$, so $L/(k+1)\le H(S)+V<k(1+c/\gamma)$. This proves the theorem.

The argument uses only the stated forcing, size and frequency assumptions. It leaves the unrestricted entropy law and Frankl's conjecture open.

\subsection{A scalar comparison near one half}

The next lemma is used with a differential inequality for maximum entropy. The logarithmic derivative does not depend on units.

\begin{lemma}\label{positive}
Put $\gamma=1-(1+\sqrt5)/4$ and let $h_2$ denote binary entropy in bits. For $1/4\le p<1/2$,
\[
 1-2p-\frac{p(1-p)h_2'(p)}{h_2(p)}
 >\gamma\left[2(1-p)-h_2(p)\right].
\]
\end{lemma}
\begin{proof}
Write $h=b h_2$ with $b=\ln 2$. Put $u=1-2p$, so $0<u\le1/2$. Expansion of $\ln(1\pm u)$ gives
\begin{align*}
 &0.735h(p)-\frac{p(1-p)h'(p)}u\\
 &\qquad=0.735b-\frac12+
 \sum_{j\ge1}\left(\frac{2j}{2j+1}-0.735\right)
 \frac{u^{2j}}{2j(2j-1)}.
\end{align*}
Only the first summand is negative. The right side is at least
\[
 0.735\cdot0.693-\frac12-(0.735/2-1/3)/4>0.
\]
On the other hand convexity of $1-h_2((1-u)/2)$ and its vanishing at zero give
\[
 \frac{\gamma}{u}\left(2(1-p)-h_2(p)\right)
 \le\gamma[1+2(1-h_2(1/4))]<0.265 .
\]
Indeed $\gamma<0.191$ by squaring and
$h_2(1/4)=2-(3/4)\log_2 3>0.808$ since $3^{17}<2^{27}$. Combining the two strict inequalities proves the claim.
\end{proof}

\section{Coupling ordered coordinates by a common quantile}\label{sec:traces}

Let $\mathcal F$ be a finite union-closed family of $N\ge 2$ sets on its union. We use bits, writing $L=\log_2 N$, $b=\ln 2$, $h$ for binary entropy in bits, $\phi=(1+\sqrt5)/2$, $\gamma=1-\phi/2$ and $c=1-h(1/4)$. A point forces another if every row containing the first contains the second.

Choose $k\ge1$ markers. Each other point must force at least one marker. Partition the other points into $w\ge1$ chains under forcing, so that on each part the possible states of a row are linearly ordered by inclusion. Equal incidence columns can go in the same chain. Write $M_j$ for the number of distinct states of chain $j$, and set
\[
D=\sum_{j=1}^w\log_2 M_j.
\]
In particular $M_j$ is at most one plus the number of points in that chain. All points of a chain force a common marker, since they all force its weakest point. Union of two states is their maximum.

\textbf{Theorem 5.1.} The sharp entropy law holds if
\[
L\ge k+\frac{w}{2b}+\sqrt{\gamma kD}.
\tag{5.1}
\]
More generally, for any real $t\ge1$ it suffices that
\[
L\ge k+\frac{w}{2bt}+\sqrt{\gamma k(D+w\log_2 t)}.
\tag{5.2}
\]
Here the conclusion is that every random member $X$ whose marker probabilities are at most $p\le1/2$ satisfies $H(X)\le Lh(p)$. Thus some marker occurs in at least half the rows.

\textbf{Theorem 5.2.} Allow in addition arbitrarily many points, each forcing one of a designated $a$ of the markers. These extra points do not count in $w$ or $D$. The same conclusion holds if
\[
L\ge \max\left\{4k,\ (a+1)\left[k+\frac{w}{2bt}+
              \sqrt{ck(D+w\log_2 t)}\right]\right\}.
\tag{5.3}
\]

For example, suppose the nonmarkers can be covered by $O(k)$ chains with at most $2^{O(k)}$ points per chain. Assign each point to one covering chain. Then $D=O(k^2)$, and a sufficient threshold for $L$ is $O(k^{3/2})$. For polynomially many points in each of these chains the threshold is $O(k\sqrt{\log k})$. The same orders hold with a bounded number of exceptional markers as in Theorem 5.2. These are subquadratic thresholds under an order hypothesis. The quadratic bound without this hypothesis still applies to arbitrary hidden orders.

For comparison with the order argument of \cite{ZL}, the product of the chains has log cardinality $D$. The square root here comes from coupling the two conditional laws on these chains.

\subsection{Entropy from changes of a quantile}

For a nondecreasing step function $f$ on $(0,1)$ with values in a finite ordered set, and a uniform input $Z$, we have
\[
H(f(Z))=\int_{0<u<v<1}\mathbf1_{\{f(u)<f(v)\}}\,d\mu(u,v),
\qquad d\mu(u,v)=\frac{du\,dv}{b(v-u)} .
\tag{5.4}
\]
Indeed restrict to $v-u\ge\epsilon$. An interval of length $l\ge\epsilon$ contributes total measure $(l\ln(l/\epsilon)-l+\epsilon)/b$ on its triangle. Subtract the triangles of the constant intervals from the triangle of length one and send $\epsilon$ to zero. The remainder is $-\sum_l l\log_2 l$, summing over the positive constant-interval lengths. Endpoints are immaterial.

Two features of (5.4) will be useful.

\begin{itemize}
\item If both $f$ and $g$ increase strictly from $u$ to $v$, so does their pointwise maximum. When $g$ is constantly the empty state, the maximum retains every increase of $f$.
\item For $f$ with at most $M$ states, the part of (5.4) with $v-u<\epsilon$ is at most $(M-1)\epsilon/b$. At fixed distance $z=v-u$, the starting points whose interval contains a jump have total length at most $(M-1)z$.

\end{itemize}

Thus one can work on a triangle of finite measure with a controlled loss, even when two conditional laws have very different atom sizes.

\subsection{Independent traces and shared quantiles}

Take a row law with the cap in the theorem. Draw its marker trace $S$ and an independent copy $T$. Sample the remaining parts in a fixed order. In both paths use the conditional law given the earlier parts of that path, sampled by the nondecreasing quantile of the next state. Use the same fresh uniform number for both paths at each part. This preserves each row law, and the union $Y$ lies in $\mathcal F$. An exceptional point is a binary part sampled before the ordinary chains.

Write $W_e$ for the sum of the exceptional entropy increments, $W_o$ for the sum on ordinary chains, and $W=W_e+W_o=H(X)-H(S)$. Put
\[
B_t=D+w\log_2 t,\qquad C_t=w/(bt).
\]
We claim
\[
H(Y)\ge H(S\cup T)+2(1-p)W+\frac{(W_o-p C_t)_+^2}{B_t}.
\tag{5.5}
\]
If $B_t=0$, all ordinary states are constant and the last term is interpreted as zero.

Fix the past uniforms at an ordinary chain $j$. The two histories are now deterministic functions of independent traces and are conditionally independent with the same law. Let $f_S,f_T$ be the next quantiles. For $u<v$ let $A_S$ indicate a strict increase of $f_S$ from $u$ to $v$, and define $A_T$ similarly. Let $I_S,I_T$ indicate the common marker of this chain on the respective traces. An absent marker forces a constant empty state. Thus the indicator of an increase of $\max(f_S,f_T)$ is at least
\[
(1-I_T)A_S+(1-I_S)A_T+A_S A_T .
\]
The three events are disjoint. Conditional on the past uniforms, the marker probabilities are unchanged. With $g_j(u,v)$ the conditional mean of $A_S$, the expected increase indicator is at least $2(1-p)g_j+g_j^2$.

Given both traces and the past uniforms, the next union state is obtained from the maximum quantile and these data determine all earlier union states. Thus (5.4), averaging and the chain rule give the linear contribution $2(1-p)W_o$ and the gain $\sum_j\mathbb E\int g_j^2\,d\mu$. For exceptional bits keep just the linear contribution by the same reasoning.

For chain $j$ restrict the square integral to $v-u\ge 1/(tM_j)$. The measure of that region is at most $\log_2(tM_j)$. The removed integral of $g_j$ is at most $p/(bt)$ after averaging, by the jump bound and the probability at most $p$ of the common marker. Before restriction the sum of these first moments is $W_o$. Cauchy--Schwarz over chains, uniforms and the retained regions therefore gives the last term of (5.5). The trace of $Y$ is $S\cup T$, which finishes the proof.

The square here is taken after conditioning on the uniforms, before integrating over them. Conditional independence of the histories given the uniforms justifies this order. Dependence of the two histories without that conditioning would preclude multiplying their probabilities.

\subsection{Proof of Theorem 5.1}

At caps strictly between zero and a quarter, use the independent union reduction of Lemma~\ref{small}. Every point inherits the marker cap. At zero a feasible row is empty almost surely. At one half use cardinality. It remains to treat $1/4\le p<1/2$.

Write $M(p)$ for maximum entropy under the marker caps alone. It is finite and concave on its feasible interval up to cap one. The maximum is attained by compactness. It is continuous from the right at the lower endpoint of feasibility, since the feasible sets are nested and compact. At a maximizer we have $W_o=W=M(p)-H(S)$. The marker cap of $Y$ is at most $2p-p^2$ by independence of $S,T$. Therefore concavity, (5.5) and the independent-trace estimate $H(S\cup T)\ge\phi(1-p)H(S)$ give
\[
p(1-p)M'_+(p)\ge (1-2p)M(p)-2\gamma(1-p)kh(p)
 +\frac{(W-pC_t)_+^2}{B_t}.
\tag{5.6}
\]
The independent-trace estimate follows by the binary entropy inequality of Chase and Lovett \cite{CL} applied conditionally to successive bits on both paths. Alternatively apply Lemma~\ref{gold} to the entropy chain rule, averaging over both histories at each step. If $B_t=0$ only the trace contributes entropy, and $L\ge k$ suffices.

Where $M(p)\ge Lh(p)$, the bound $H(S)\le kh(p)$ and $2p\le h(p)$ give
\[
W-pC_t\ge (L-k-C_t/2)h(p)\ge\sqrt{\gamma kB_t}\,h(p).
\]
Substitution into (5.6), using $L\ge k$ and $2(1-p)\ge h(p)$, gives
\[
\begin{aligned}
&p(1-p)(M'_+(p)-Lh'(p))\\
&\quad\ge Lh(p)\left[1-2p-\frac{p(1-p)h'(p)}{h(p)}
-\gamma(2(1-p)-h(p))\right]>0.\end{aligned}
\]
The last strict inequality is the scalar comparison in Lemma~\ref{positive}, with entropy converted to bits. A positive violation cannot return to zero by local absolute continuity and integration up to its first zero. This contradicts $M(1/2)\le L$, proving Theorem 5.1.

\subsection{Proof of Theorem 5.2}

Assume a violation at $1/4\le p<1/2$ and put $z=1-2p$. We use two estimates from the matrix argument, Sections 4.1 and 4.2,
\[
H(S\cup T)\ge H(S)-ck,\qquad
(1+z)W_e\le (1-1/(a+1))L .
\tag{5.7}
\]
The first applies to independent traces of any law with this cap. The second uses only the entropy increments of the exceptional points after exposing the full trace. In particular the presence of the ordinary chains imposes no change in its rank bound.

For clarity, assign the exceptional points to their $a$ markers. Let $m_s(i)$ be the sum of their entropy increments assigned to $i$, conditional on trace $s$. Form
\[
e_{st}=1-\frac{\sum_{i\notin t}m_s(i)+\sum_{i\notin s}m_t(i)}L .
\]
These entries are in $[0,1]$ by considering independent rows with given traces. The union displays the two indicated projections and their entropy is at least the retained increments. The diagonal entries are one. The form vanishes on the subspace orthogonal to the constant vector and the $a$ columns $m_s(i)$, so there are at most $a+1$ positive eigenvalues. After multiplying rows and columns by the square roots of the trace probabilities, the trace of the matrix is one. The sum of squared eigenvalues is at least $1/(a+1)$ by Cauchy--Schwarz on the positive ones. Thus $1/(a+1)\le\mathbb E e_{ST}^2\le\mathbb E e_{ST}\le 1-2(1-p)W_e/L$, as claimed.

By the chord of $h$ between $1/4$ and $1/2$, $(1+z)h(p)\ge1+2z/5$ on this interval. Thus (5.7) gives
\[
(1+z)W_o>L/(a+1)-k+z(2L/5-k)\ge C_t/2+\sqrt{ckB_t}.
\]
Since $(1+z)p\le1/2$, the square in (5.5) contributes more than $ck/(1+z)^2$ after division by $B_t$. If $B_t=0$, the preceding strict bound already contradicts $W_o=0$. In the other case, (5.5) and (5.7) now give
\[
L\ge H(Y)>L+z(2L/5-k)-ck+ck/(1+z)^2\ge L.
\]
The last comparison follows from $1-(1+z)^{-2}\le2z$, $c<1/5$ and $L\ge4k$. The reduction of the smaller caps is as in Section 5.3.

\subsection{Why ordering the original bits alone can be expensive}

The following example separates the parameter in (5.1) from the expected number of simultaneous branching steps in a fixed bit order. To define the latter count, sample the hidden bits one at a time using the same uniforms on all traces, and use the conditional uniform row law on each trace. Count a position if at least one trace has conditional bit probability strictly between zero and one given its own earlier realized bits. Take expectation over the uniforms.

Here is the corresponding sufficient test, also explaining why conditional uniformity matters. At a maximizer under marker caps the conditional law on each positive trace is uniform. Use the same construction on the other traces as well. If $g_j$ denotes the mean conditional bit entropy over the trace at position $j$ with earlier uniforms fixed, it vanishes whenever this position is uncounted. When both traces are active the union bit has conditional entropy equal to one of their two entropies and thus at least their product. This gives the square $g_j^2$ after averaging, in addition to the two one-sided contributions on inactive traces. Writing $m$ for the expected count, Cauchy--Schwarz gives
\[
 W^2=\left(\sum_j\mathbb E g_j\right)^2
 \le m\sum_j\mathbb E g_j^2 .
\]
Thus in (5.6) one may use $C_t=0$ and $B_t=m$ in the binary construction, yielding the criterion $L\ge k+\sqrt{\gamma k m}$ by the proof of Theorem 5.1. If $m=0$ the conditional entropy vanishes. We compare the two criteria on a family where the binary count is large for every order.

Let $d\ge3$ be an integer, $k=d^4$, and $M=2^{d^2}$. Use $k$ markers and $k$ disjoint chains each having $M$ states indexed $0,\ldots,M-1$. State $j$ is an initial segment of length $j$. A chain can be nonzero only when the corresponding marker is present. Include the empty row and use two layers of nonempty rows.

\begin{itemize}
\item Include every trace missing exactly $d^2$ markers. For each pair $(i,j)$ with $1\le i\le k$ and $1\le j<M$, assign a distinct such trace containing $i$. On that trace allow exactly the two states $j-1,j$ on chain $i$. Set every other present marker's chain to its top state. On unassigned traces in this layer set all present markers' chains to their tops.
\item On every trace missing fewer than $d^2$ markers, allow any tuple respecting the marker condition with at most $d^3$ chains below their tops, counting even absent markers' chains.

\end{itemize}

The assignment exists by greedy choice. For each $i$ there are $\binom{k-1}{d^2}\ge((k-1)/d^2)^{d^2}>kM$ available traces before any choices. Within one trace of the first layer taking maxima preserves its choices. Every nonempty row has at most $d^3$ chains below top, since $d^2+1\le d^3$. Taking maxima preserves this property and distinct first-layer traces have union in the second layer. This proves closure. The marker columns are incomparable, and a point in chain $i$ forces no marker besides $i$, as seen by taking second-layer traces missing a single other marker.

Here $D=d^6$ and $L\ge d^5$ by varying a fixed set of $d^3$ chains on the full trace. Also $L\le 1+2k+d^5$ by choosing the trace, the positions below top and their states. Condition (5.1) holds for large $d$ since $\sqrt{\gamma}<1$. In any common bit order, point $j$ of chain $i$ is always a branching step for the trace assigned to $(i,j)$, regardless of the past uniforms. The two rows with that trace differ only at this point. Consequently the binary count is at least $k(M-1)$, exponential in $\sqrt k$, while the new bound uses the logarithms of the alphabet sizes.

For lattices one may encode every element by its missing join-irreducibles as in the lattice corollary of the preceding section. Use the maximal join-irreducibles as markers. A chain of remaining join-irreducibles gives linearly ordered states, and the missing-point rule gives the required forcing. Either theorem therefore implies that some maximal join-irreducible lies below at most half the elements under its size hypothesis. The unrestricted sharp law and Frankl's conjecture remain open here.

\section{Fractional marker covers for chains}\label{sec:frac}

This combines the common quantile identity with fractional marker covers. The bound depends logarithmically on the number of possible states of a long chain. No single marker has to be forced.

Let $\mathcal F$ be any finite union-closed family of $N\ge2$ sets on its union, write $L=\log_2 N$, and use bits throughout. Choose $k\ge1$ markers. Partition the remaining points into parts such that on each part the possible intersections with a row are totally ordered by inclusion. Discard constant parts. For part $j$, take nonnegative weights on the markers of sum at most $1+\delta$, with $\delta\ge0$, giving total weight at least one to the marker trace of each row meeting this part. Weights may depend on $j$.

If part $j$ has $M_j$ states, choose costs $(B_j,C_j)$ as follows.

\begin{itemize}
\item For a binary part take $(1,0)$.
\item For a larger part choose any real $t_j\ge1$ and take $(\log_2(t_j M_j),(1+\delta)/(t_j\ln2))$.

\end{itemize}

Set $B=\sum_j B_j$, $C=\sum_j C_j$, $\gamma=1-(1+\sqrt5)/4$.

\textbf{Theorem 6.1.} If
\[
 L\ge k+\frac{C+\delta B+\sqrt{\delta^2B^2+2\delta BC+4\gamma k B}}2 ,
\]
then $H(X)\le L h(p)$ for every random row whose point frequencies are at most $p\le1/2$. In particular the family has a point in at least half the rows.

\textbf{Proof.} If $B=0$ the markers determine the row and subadditivity suffices. Otherwise, use the first construction of the chain argument, with independent traces and a fresh shared uniform for each part. Write $Y$ for the union, $S$ for the first trace and $W=H(X\mid S)$. Then
\[
 H(Y)\ge(2-2\gamma)(1-p)H(S)+2(1-p-p\delta)W+
 \frac{(W-p C)_+^2}B . \tag{6.1}
\]

Indeed, in the quantile proof use the indicator that the trace has weight at least one for the current part. Its probability given the past uniforms is at most $(1+\delta)p$ by the trace law. When the indicator is zero the state is empty, so the same disjoint events give the linear term and the square integral. For truncation the expected loss is at most $p C_j$, since a nonconstant conditional quantile requires an active trace and the loss per such quantile is at most $1/(t_j\ln2)$. For binary parts the maximum of two binary quantiles has entropy equal to one of the two entropies, hence at least their product. This gives the square of the mean conditional entropy with no truncation. Cauchy--Schwarz combining these contributions proves (6.1).

The union has all its frequencies at most $2p-p^2$. Indeed membership of a point is a threshold of the uniform for its part. Conditional on preceding uniforms the two conditional probabilities $x,y$ are independent with the same mean. The union probability averages $\max(x,y)\le x+y-xy$. Apply concavity of $2z-z^2$ upon removing the conditioning.

Take $M(p)$ to be the maximum entropy under \textbf{all} point caps and use (6.1) at a maximizer for $1/4\le p<1/2$ with $M(p)\ge Lh(p)$. Then $R=W/h(p)\ge L-k$, so
\[
 (W-pC)_+^2/B-2p\delta W
 \ge h(p)^2[(R-C/2)^2/B-\delta R]\ge\gamma k h(p)^2 .
\]
Here $2p\le h(p)$ and the assumed lower bound on $L-k$ is the larger root of the relevant quadratic. Thus (6.1) yields exactly the derivative estimate following (5.6) in the chain proof, now with caps on all points. The same integration up to one half excludes a violation, and the independent union reduction covers all smaller positive caps. The zero cap is immediate.

\subsection{Allowing additional rare points}

One can allow a further set of points with no cover whatsoever, using their frequencies in the uniform law. To make this precise, fix the markers and the partition of the covered points as above. There may now also be any number of additional points, each occurring in at most $N^{1/3}$ rows. The cover costs concern only the original covered points, and the marker traces and states are taken on the full family. As above, all entropies in this section are in bits.

\begin{prop}\label{rare}
Let $\rho=6/25+\delta$. With the additional points just described the family is sharp provided
\[
 L\ge105,\qquad
 \frac{11}{175}L\ge \frac{11}{25}k+\frac{\rho C}2+\frac{\rho^2B}4.
\]
\end{prop}

\begin{proof}
Suppose (1.1) fails. By the same replacement as in Lemma~\ref{small} we may take $2/7\le p<1/2$, since $2/7<1-1/\sqrt 2$ and hence the last step starting below $2/7$ stays below one half. Fix a violating row law. Its entropy exceeds $6L/7$, since $h(2/7)>6/7$ is equivalent to $7^7>2^8 5^5$. For an additional point with inclusion probability $r$, condition on its bit. The support bound gives
\[
 H(X)\le1+rL/3+(1-r)L.
\]
Thus $r<(3/2)(1/7+1/L)\le8/35$. In particular $\varphi(1-r)>31/25$.

Sample the whole initial segment consisting of markers and additional points independently on the two paths, in that order. Use the shared quantiles only on the covered parts. Put $V$ for the entropy of the additional points conditional on the markers, and $W$ for the entropy of all covered parts conditional on this whole initial segment. Lemma~\ref{gold} bounds the union contribution of the additional points below by $(31/25)V$, since it holds at each increment. The marker contribution is at least $H(S)-k/5$ by Section 4.2.

As in (6.1), the contribution of the covered parts is at least
\[
 (1-\delta) W +\frac{(W-C/2)_+^2}{B}
 \ \ge\ \frac{31}{25} W-\frac{\rho C}2-\frac{\rho^2 B}4 .
\]
For the first inequality, the trace remains independent of the uniforms and the indicator bound is unchanged. The second follows by completing the square when $W\ge C/2$, and directly otherwise. If $B=0$ omit the fraction and use $W=0$. Adding and using $H(S)\le k$ gives
\[
 L\ge H(Y)\ge
 \frac{31}{25} H(X)-\frac{11}{25}k-\frac{\rho C}{2}
 -\frac{\rho^2 B}{4}>L.
\]
The last inequality uses $(31/25)(6/7)-1=11/175$.
\end{proof}

\begin{example}
Take 21 markers, two disjoint sets of data points each of size $d\ge500$, and $\lfloor d/6\rfloor$ additional points. Use the following rows.
\begin{enumerate}
\item On any subset of markers $3,\ldots,21$ include the row with all other points absent.
\item On every marker trace of size at least 20 include both complete data sets together with any subset of the additional points.
\item On the trace missing just marker 1 also allow any subset of the first data set together with the entire second and no additional points. On the trace missing just marker 2 interchange the data sets.
\end{enumerate}
Unions within the third type on the same trace preserve its choices. Two different traces there give full data and the full marker trace. Joining to a row of the first type does not change a third-type trace. Joining any row to one of the second type stays in the second type. Thus the family is union-closed.

No data point forces an individual marker. Each is covered by weights $1/20$ on all markers. Use $2d$ binary parts with $\delta=1/20$, $B=2d$, $C=0$. Each additional point occurs in $22\cdot 2^{\lfloor d/6\rfloor-1}\le2^{d/3}$ rows, while $L\ge d$. The criterion follows from
\[
 \frac{11}{25}\cdot21+\frac{(29/100)^2}2d
 \le\frac{11}{175}d
 \qquad(d\ge500).
\]
In particular a large drop in the number of choices on passing to the full trace is allowed. The fibers here need not be nested, unlike the systems to be considered in Section 8.
\end{example}

\section{Simultaneous entropy transport for increasing events}\label{sec:gates}

Write $H$ for entropy in nats, $h$ for binary entropy, $L=\ln 2$ and $D$ for relative entropy. A finite family $\mathcal B$ satisfies the sharp law if every random member $X$ with coordinate inclusion probabilities at most $p\le 1/2$ satisfies $H(X)\le h(p)\log_2|\mathcal B|$.

\textbf{Multiple activation theorem.} Take arbitrary finite union-closed input families $\mathcal B_i$ and output families $\mathcal T_j$, on pairwise disjoint ground sets, all containing the empty set and satisfying the sharp law. Choose any tuple of input members. Let $I_i$ indicate that input $i$ is nonempty. For each $j$ fix any increasing Boolean function $g_j$ of the full vector $I$. When $g_j(I)=1$, allow any choice from $\mathcal T_j$. Otherwise require the empty set there. Let $\mathcal S$ consist of all resulting unions. Then $\mathcal S$ is union-closed and satisfies the sharp law. The bound is strict at $0<p<1/2$ if at least one output of size greater than one has a nonconstant gate on the realizable inputs.

The inputs to different gates may overlap arbitrarily. For example, allow any subset of the vertices of a hypergraph. Allow one optional label per hyperedge when at least two of its vertices are present, and another when every vertex is present. Each label may itself be a set from a family as above. No independence hypothesis is imposed on the law on the rows. The theorem can be iterated with entire constructions as blocks.

\subsection{A transport inequality independent of the set families}

On the Boolean cube let $\mu_r$ be the product probability with bit probabilities $1-(1-r)^{a_i}$ for arbitrary real $a_i\ge1$. For $0<p<q<1$ put
\[
\kappa=\frac{\ln(1/p)}{\ln(1/q)},\qquad
\phi_{p,q}(s)=\frac{\kappa s}{1+(\kappa-1)s}.
\]

\textbf{Transport theorem.} For any probability $P$ on the cube there is one probability $Q$ on the same cube satisfying
\[
D(Q\|\mu_q)\le D(P\|\mu_p),\qquad Q(G)\ge\phi_{p,q}(P(G))
\quad\text{for every increasing event }G .
\]

Thus even for a dependent initial law we can multiply the odds of \emph{all} increasing events by at least $\kappa$ while changing the reference measure. We first prove a differential estimate for an arbitrary finite list of increasing events $G_j$ with coefficients $v_j>0$. Discard impossible events. Put
\[
V(x)=\sum_j v_j\mathbf1_{G_j}(x),\qquad
Z(r)=\mathbb E_{\mu_r}e^V,
\]\[
P_r(x)=\mu_r(x)e^{V(x)}/Z(r),\qquad s_j=P_r(G_j).
\]
The key estimate, with the coefficients held fixed during differentiation, is
\[
r\ln(1/r)\frac{d}{dr}\ln Z(r)\ \ge\ \sum_j v_j s_j(1-s_j). \tag{7.1}
\]

\subsubsection{From a derivative to intersections of events}

For any increasing event with probability $f(r)$ under $\mu_r$,
\[
r\ln(1/r) f'(r)\ge f(r)\ln(1/f(r)). \tag{7.2}
\]
Indeed at independent bit parameters $\theta_i$ tensorization of entropy applied to an indicator \cite{BLM} gives $\sum_i\theta_i\ln(1/\theta_i)\partial_{\theta_i} f\ge f\ln(1/f)$. To see this, the functional $\mathbb E[W\ln W]-(\mathbb E W)\ln(\mathbb E W)$ on nonnegative functions is bounded by the sum of expected one-coordinate functionals. Split off one coordinate by conditioning, then induct on the conditional average using convexity by the log-sum inequality. For an increasing indicator the one-coordinate functional is zero unless the bit is pivotal, which has probability $\partial_{\theta_i} f$. For $\theta=1-(1-r)^a$, $a\ge1$, we have $\theta\ln(1/\theta)\le r\ln(1/r)\theta'(r)$. On dividing by $(1-r)^a$ and setting $y=-\ln(1-r)$ this follows from $B(ay)\le aB(y)$ where $B(y)=(e^y-1)\ln(1/(1-e^{-y}))$. Indeed $B(0)=0$ by continuity and $B'(y)=\sum_{n\ge2}e^{-(n-1)y}/n$ decreases. This proves (7.2).

Fix $r$ and abbreviate $\mu=\mu_r$, $P=P_r$. For a set $A$ of indices write $F_A=\bigcap_{j\in A}G_j$, $c(A)=-\ln\mu(F_A)$ and $b_j=e^{v_j}-1$. The empty intersection is the whole cube. Every intersection has positive probability since it contains the top. Expansion gives
\[
Z=\sum_A\mu(F_A)\prod_{j\in A} b_j.
\]
Sample $X\sim P$, then independently mark each true event $G_j(X)$ with probability $\rho_j=1-e^{-v_j}$, giving a set $K$ of marks. Its probability of equaling $A$ is exactly the corresponding summand divided by $Z$, by cancellation of the unmarked factors. Hence (7.2) applied term by term bounds the left side of (7.1) below by $C=\mathbb E c(K)$.

\subsubsection{Two samples with complementary marking rules}

Let $Y$ be an independent copy of $X$. With fresh coins mark its true events \textbf{only among those false on $X$}, with probabilities $\rho_j$, forming $J$. Write $W=K\cup J$. For increasing events under the product measure $\mu$, probabilities of intersections are at least the products of the probabilities. This form of the Harris inequality \cite{Harris} follows by induction, conditioning on one bit and observing that the two conditional probabilities are increasing functions of that bit. Consequently $c(W)\le c(K)+c(J)$.

Write $\mathsf I$ for mutual information. Given $X$, the posterior law of $Y$ after observing $J$ is supported on $F_J$, so its divergence from $\mu$ is at least $c(J)$ by conditioning $\mu$ on $F_J$. Averaging and using independence of $X,Y$ yields
\[
\mathbb E c(W)\le C+D(P\|\mu)+\mathsf I(Y;J\mid X).
\]
Since $J$ can be recovered from $W,X$, we also have $\mathsf I(W;X,Y)\ge\mathsf I(Y;J\mid X)$. Apply the entropy variational inequality for the displayed sum for $Z$ using the law of $W$:
\[
\begin{aligned}
\ln Z
&\ge H(W)+\sum_j\Pr(j\in W)\ln b_j-\mathbb E c(W)\\
&\ge H(W\mid X,Y)+\sum_j\Pr(j\in W)\ln b_j-C-D(P\|\mu)\\
&=\sum_j (2s_j-s_j^2)v_j-C-D(P\|\mu).
\end{aligned}
\]
Indeed, given $X,Y$, each event true on at least one sample is tested exactly once with independent coins, and $h(\rho_j)+\rho_j\ln b_j=v_j$. But $\ln Z=\sum_j v_j s_j-D(P\|\mu)$ by the definition of $P$. Subtraction proves $C\ge\sum_j v_j s_j(1-s_j)$ and hence (7.1).

\subsubsection{Interpolating the odds}

For arbitrary nonnegative $w_j$ and fixed $q$, abbreviate $\phi_r=\phi_{r,q}$ on $p\le r\le q$, using $\phi_q(s)=s$. Consider
\[
M(r)=\max_R\left\{\sum_j w_j\phi_r(R(G_j))-D(R\|\mu_r)\right\}.
\]
The maximum ranges over all laws on the finite cube. The optimizer is unique by strict concavity since $\phi_r$ is concave. It has full support by the infinite entropy slope at a missing atom, and varies continuously by compactness and uniqueness. At any interior $r$, write $s_j=R(G_j)$ at this optimizer. Differentiating in the probability vector under the sum constraint shows that $R$ is precisely the tilted law in (7.1) with $v_j=w_j\phi_r'(s_j)$, where the prime is the derivative in $s$. Zero coefficients may be discarded.

Differentiate the objective in $r$ holding $R$ fixed. This gives $M'(r)$ by bounding the difference quotient from the two optimizing laws and using continuity. The derivative from $-D$ equals $\mathbb E_R[\partial_r\ln\mu_r]$, which is the derivative of $\ln Z(r)$ with these $v_j$ held fixed. Direct differentiation gives
\[
\partial_r\phi_r(s)=-\frac{s(1-s)\phi_r'(s)}{r\ln(1/r)}.
\]
Therefore (7.1) gives $M'(r)\ge0$. Evaluating the endpoint maximum by relative entropy gives, for every initial law $P$,
\[
\sum_j w_j\phi_{p,q}(P(G_j)) -D(P\|\mu_p)
\le\ln\mathbb E_{\mu_q}\exp\left(\sum_j w_j\mathbf1_{G_j}\right). \tag{7.3}
\]

To obtain the simultaneous law $Q$, take the finite list of all nonempty increasing events and write $z_j=\phi_{p,q}(P(G_j))$. Minimize $D(Q\|\mu_q)$ subject to $Q(G_j)\ge z_j$. For any $B>0$ first penalize violations by adding $B\sum_j(z_j-Q(G_j))_+$ to the divergence. By compact convex minimax \cite{Sion} on the probability simplex and the box $[0,B]^m$ of multipliers, the penalized minimum is the maximum over that box of $\sum_j w_j z_j-\ln\mathbb E_{\mu_q}\exp(\sum_jw_j\mathbf1_{G_j})$. Here $m$ is the number of events, and the objective before minimizing is continuous, convex in $Q$ and affine in the multipliers. Inequality (7.3) bounds this minimum by $D(P\|\mu_p)$. A convergent subsequence of minimizers as $B\to\infty$ now gives the asserted feasible $Q$ with the claimed divergence bound.

\subsection{Using the transport for many outputs}

We first treat $1/4\le p<1/2$. Put $\alpha=h(p)/L$, $\phi=\phi_{p,1/2}$ and $\kappa=\ln(1/p)/L$. We need
\[
t(s)=\frac{s h(\min(1/2,p/s))}{h(p)}\le \phi(s),\qquad t(0)=0. \tag{7.4}
\]
The inequality is strict for $0<s<1$. For $s\ge2p$ set $x=p/s$. Equivalently we need $h(x)(1+(\kappa-1)p/x)\le\kappa h(p)$. Equality holds at $x=p$. The derivative in $x$ has the sign of
\[
\frac{x^2 h'(x)}{-\ln(1-x)}-(\kappa-1)p .
\]
The first term is decreasing on $[p,1/2]$, since $x/(-\ln(1-x))$ decreases and $xh'(x)$ is nonnegative and decreasing there by $\ln3<4/3$. At $x=p$ the sign is strictly negative by $h(p)<\kappa(-\ln(1-p))$. Indeed
\[
\frac{h(p)}{\ln p\,\ln(1-p)}
=\int_0^1(p^u+(1-p)^u)\,du<1/L
\]
by strict concavity and symmetry in $p$ and evaluation at $1/2$. For $s\le2p$ the ratio $t(s)/s$ is constant on positive arguments while $\phi(s)/s$ decreases, proving (7.4).

Discard singleton input families by fixing their indicators at zero. Let $a_i=\log_2|\mathcal B_i|$, $a=\sum_i a_i$, $w_j=\ln|\mathcal T_j|$. Under independent uniform choices in all input families the indicators have law $\mu_{1/2}$. Disjointness gives unique recovery of the inputs and outputs. Thus
\[
\ln|\mathcal S|=aL+\ln\mathbb E_{\mu_{1/2}}\exp\left(\sum_j w_jg_j\right). \tag{7.5}
\]

Now take an arbitrary law on $\mathcal S$ with marginals at most $p$. Let $P$ be its law on input indicators and write $s_j=P(g_j=1)$. We claim that the random input choices satisfy
\[
H(B_1,\ldots,B_k)\le a h(p)-D(P\|\mu_p). \tag{7.6}
\]
To prove this, put $\lambda=\ln((1-p)/p)$. On a sharp-law family of size $2^c$ any law of maximum marginal $v$ has entropy at most $c\ln(1+e^{-\lambda})+c\lambda v$, by tangency at $p$ below half and the support bound above half. For a law $R$ on its nonempty members with maximum marginal $u$, apply this to a mixture of $R$ of mass $d$ with the empty row of mass $1-d$. Maximizing $h(d)+d(H(R)-c\lambda u)$ over $d$ gives
\[
H(R)\le\ln((1+e^{-\lambda})^c-1)+c\lambda u .
\]
Condition on input $i$ being nonempty, of probability $d_i>0$. Its conditional maximum marginal is at most $p/d_i$. By the chain rule, subadditivity and discarding other indicators from the conditioning,
\[
H(B_1,\ldots,B_k)\le H(P)+\sum_i d_i\ln((1+e^{-\lambda})^{a_i}-1)+a\lambda p.
\]
The same estimate holds for zero $d_i$ by bounding the corresponding entropy contribution by zero. The logarithms are the log odds of the individual indicators under $\mu_p$, proving (7.6).

Given the inputs, the entropy of output $j$ is bounded, after averaging, by $s_j$ times its entropy conditional only on activation. Its marginals there are at most $p/s_j$ if activated with positive probability. The output sharp law or the support bound therefore gives at most $\alpha w_j t(s_j)$ for this contribution. Adding (7.6), then applying (7.4) and (7.3), gives
\[
\begin{aligned}
H(X)&\le a h(p)-D(P\|\mu_p)+\alpha\sum_j w_j t(s_j)\\
&\le a h(p)+\alpha\ln\mathbb E_{\mu_{1/2}}\exp\left(\sum_j w_jg_j\right)
-(1-\alpha)D(P\|\mu_p)\\
&\le \alpha\ln|\mathcal S|.
\end{aligned}
\]
If $P\ne\mu_p$ there is strictness. Otherwise a nonconstant gate with positive coefficient has $0<s_j<1$ so (7.4) gives strictness.

\subsection{Small caps}

The family $\mathcal S$ is union-closed: inputs and outputs are separately union-closed and an enabled gate remains enabled under enlargement of the indicator vector. Use Sawin's two-sample entropy inequality \cite[Thm.~2]{Sawin} in its small-marginal range. For $0<p<1/4$ and independent copies $X,X'$ of a random set with marginals at most $p$, it gives
\[
H(X\cup X')\ge \frac{h(2p-p^2)}{h(p)}H(X).
\]
A direct proof was given in Lemma~\ref{small}.

The union stays in the family and has marginals at most $2p-p^2$. Repeatedly replace the cap by $2p-p^2$ while it is below $1/4$, taking independent copies of the current law each time. The caps reach $[1/4,7/16]$ in finitely many steps because the absence bound is squared. The ratio of entropy to binary entropy of the cap cannot decrease. Thus the result including strictness follows from Section 7.2. Caps zero and one half are immediate.

The increasing-event transport applies to arbitrary dependencies of the initial law. The application to families uses a full Cartesian product of available inputs and a full product of allowed outputs for each input. General union-closed families need not have this form.

\subsection{Optimality of the universal odds multiplier}

Even if only one event is requested, the constant $\kappa=\ln(1/p)/\ln(1/q)$ of Section 7.1 cannot be increased uniformly in the dimension. Take all dimensions $a_i=1$ and let $G$ require all $n$ bits to be one. Fix $0<s<1$ and form $P$ from $\mu_p$ by giving $G$ probability $s$ and preserving both conditional laws. Then

\[
D(P\|\mu_p)=s n\ln(1/p)-h(s)-(1-s)\ln(1-p^n).
\]

For any candidate $Q$ with $Q(G)=t$, grouping according to this event gives $D(Q\|\mu_q)\ge t n\ln(1/q)-\ln2$. If an odds multiplier $K$ worked in every dimension with no increase in divergence, we would have $t\ge Ks/(1+(K-1)s)$, so on dividing by $n$ and passing to the limit,

\[
\frac{K}{1+(K-1)s}\le\frac{\ln(1/p)}{\ln(1/q)}.
\]

Now send $s$ to zero. This proves optimality of the dimension-independent multiplier, without asserting pointwise optimality at fixed event probability.

\section{Sharp entropy when output coordinates split and merge}\label{sec:chain}

Let a finite union-closed family containing the empty set be \textbf{sharp} if every random member of coordinate frequencies at most $p\le1/2$ satisfies $H\le h(p)\log_2 N$, for family size $N$. Here entropy and binary entropy are in bits. The question is posed in \cite{Curve}. For a nontrivial family the uniform law then gives an element of frequency at least one half.

The coordinates may be tied together differently over different inputs. No common coordinate of maximum conditional probability is required. We extend the preceding activation theorem by assigning hidden choices to visible coordinates. This also relates to the opening rules in \cite{ZF}.

\subsection{Boolean rings over nonempty indicators}

Take disjoint input blocks ranging freely over sharp families $\mathcal B_i$. The input rows are visible. Let $I$ be the set of indices with nonempty input row. On a separate set $W$ prescribe a finite Boolean ring of sets $\mathcal T_I$, meaning a nonempty family closed under unions and set differences. Require only
\[
I\subseteq J\quad\Longrightarrow\quad\mathcal T_I\subseteq\mathcal T_J.
\]
Include any $Y\in\mathcal T_I$ in the output. Several systems on separate ground sets can be used simultaneously, allowing every combination for each input. The whole family is union-closed by nesting. Neither independence of inputs nor conditional independence of outputs is assumed in the entropy estimate.

\textbf{Theorem 8.1.} The resulting family is sharp for every such prescription. Its size is
\[
N=\sum_I\prod_{i\in I}(|\mathcal B_i|-1)\prod_{\text{systems}}|\mathcal T_I|.
\]

A ring here need not have $W$ as its top. Its nonempty minimal members are pairwise disjoint, since intersection is available by set difference. Every member is their union, since any nonempty remainder would contain another minimal member. These minimal members are called atoms.

Order $W$ once. In each fiber select the first point of each atom. \textbf{Every selected point stays selected when the input pattern increases.} Indeed its old atom becomes a union of new atoms. The new atom containing that point is contained in the old one. Thus selection of a given point is an increasing event on input patterns. The selected bits determine the output and every binary string on them occurs exactly once. This proves the combinatorial part of the theorem. We give the entropy argument for a more general construction next.

\subsection{A fractional assignment theorem}

In the same input model, replace the rings by any output families $\mathcal T_I$ containing the empty row with
\[
U\in\mathcal T_I,\quad V\in\mathcal T_J
\quad\Longrightarrow\quad U\cup V\in\mathcal T_{I\cup J}.
\]
For each system let the output coordinates be grouped into channels $j$. A channel is a specified list of observed bits. Lists may overlap. Associate to each channel a fixed nontrivial sharp alphabet $\mathcal C_j$ of binary rows of the same length as the list.

For each $I$ suppose there is a bijective description of the fiber by tuples of letters, one letter from each of finitely many sharp alphabets $\mathcal A_{I,a}$. Different fibers can have different numbers of letters. Assume the following assignment is available.

\begin{itemize}
\item For each letter position $a$, split a unit of mass among channels $j$ having $\mathcal C_j=\mathcal A_{I,a}$, with amounts $w_{I,a,j}\ge0$. If the amount is positive, the letter is coordinatewise bounded above by the observed bits on that channel, for every tuple in the fiber.
\item For each channel the load $d_j(I)=\sum_a w_{I,a,j}$ lies in $[0,1]$ and is increasing in $I$.

\end{itemize}

There is no compatibility assumption on which letter a given channel represents at successive patterns. The loads alone have to increase. In particular splitting an atom into smaller atoms is allowed. The hypotheses are finite conditions on the descriptions and assignments, independent of the law to be bounded.

\textbf{Theorem 8.2.} Under these assumptions the full family is sharp.

\textbf{Proof.} Write $B$ for the full input, $P$ for the law of $I$ and $\bar h(r)=h(\min(r,1/2))$ for $r\ge0$. Work first with $1/4\le p<1/2$. For a channel $j$, conditional on $I$, mix the laws of the corresponding letters with probabilities $w_{I,a,j}/d_j(I)$ when the load is positive. Call the mixture $R_{I,j}$. If the load is zero use the empty letter. For every bit $k$ of the channel,
\[
\mathbb E_P R_{I,j}(\text{bit }k=1)\le p,
\]
because every contributing letter is dominated by the observed bits. Subadditivity in the tuple and entropy concavity give
\[
H(Y\mid B)\le H(Y\mid I)
\le\sum_j\mathbb E_P[d_j(I) H(R_{I,j})].
\]

Decompose each load as a nonnegative sum $\sum_l b_{jl}\mathbf1_{G_{jl}}$ of increasing events by taking successive differences of its distinct levels, allowing the whole space as an event. Conditional on an event of probability $s_{jl}>0$, the averaged letter distribution has cap at most $p/s_{jl}$. Concavity and sharpness or the support bound give
\[
H(Y\mid B)\le
\sum_{j,l} b_{jl}\log_2|\mathcal C_j|\ s_{jl}\bar h(p/s_{jl}).
\tag{8.1}
\]
Zero probability terms vanish. The same coefficients give an \textbf{exact} size identity because the letter descriptions are bijections:
\[
\log_2|\mathcal T_I|=\sum_j d_j(I)\log_2|\mathcal C_j|.
\tag{8.2}
\]

Pool the pairs $(j,l)$ of all systems into indices $e$ with weights $v_e=b_{jl}\log_2|\mathcal C_j|$. Discard trivial input blocks by fixing their indicators at zero. Put $a_i=\log_2|\mathcal B_i|$, $a=\sum_i a_i$, and let $\mu_r$ be product measure on indicators with probabilities $1-(1-r)^{a_i}$. Under independent uniform input rows the indicator law is $\mu_{1/2}$, so (8.2) yields
\[
\log_2 N=a+\log_2\mathbb E_{\mu_{1/2}}2^{\sum_e v_e\mathbf1_{G_e}} .
\]

Use simultaneous transport, equations (7.3), (7.4) and (7.6), converted from nats to bits. With $\kappa=\log_2(1/p)$, $\phi(s)=\kappa s/(1+(\kappa-1)s)$ and $D$ the relative entropy in bits, these give
\[
\begin{aligned}
H(B)&\le a h(p)-D(P\Vert\mu_p),\\
s\bar h(p/s)&\le h(p)\phi(s),\\
\sum_e v_e\phi(s_e)&\le D(P\Vert\mu_p)+
\log_2\mathbb E_{\mu_{1/2}}2^{\sum_e v_e\mathbf1_{G_e}} .
\end{aligned}
\]
The input alphabets are sharp, each nontrivial $a_i$ is at least one, and the events are increasing as required. Adding (8.1) to the input bound therefore gives
\[
H(\text{full row})\le h(p)\log_2 N-(1-h(p))D(P\Vert\mu_p).
\]

At zero and one half the claim is immediate. Below a quarter use Lemma~\ref{small}. For independent copies $U,V$ of the full row at cap $p<1/4$,
\[
H(U\cup V)/h(2p-p^2)\ge H(U)/h(p).
\]
The union is still a row with cap $2p-p^2$. Iteration squares the complementary cap until reaching $[1/4,7/16]$. This proves the claim at the initial cap. Theorem 8.1 follows using binary letters assigned to the selected points there. $\square$

\subsection{Overlapping generators}

Theorem 8.2 applies to a larger class than rings. Suppose $\mathcal T_I$ consists of all unions of members of a specified list $\mathcal D_I$ of nonempty sets. Assume each listed set contains a point belonging to no other listed set at the same pattern, and the lists generate nested families. The unions are then in bijection with subsets of the list, by inspecting those private points.

\textbf{Corollary 8.3.} It suffices that there be a single ordering of $W$ in which the first points of the listed sets are distinct within each list.

Indeed the first point of a listed set at $I$ remains a first point at $J\supseteq I$. Express the old set as a union of listed sets at $J$. A set contributing that point has it as first point. Assign the letter stating whether a set was chosen to its first point. Choosing the set forces that observed bit, even though another set may turn it on as well. Thus the observed bit need not determine the letter. Distinctness gives loads zero or one, and the argument above gives monotonicity.

For example, on ordered points $1,2,3,4,5$, take two arbitrary increasing events $A,B$ of the input. Permit the union of any enabled generators. Enable $\{1,2,4\}$ on $A$ and $\{2,3,5\}$ on $B$. On $A\cap B$ one can instead give the three generators $\{1,4\},\{2\},\{3,5\}$. On a pattern where both events hold the two old generators are still attainable. To allow overlap also at the top, add the same sixth point to every generator in these lists. The private points still exist, the first points are still distinct, and the intersection of two top generators is now a singleton which is not an output. Thus the system need not form a ring.

\subsection{Arbitrary sharp letters and examples with no shared maximum}

Let $\mathcal C$ be any fixed nontrivial sharp family. At each pattern partition some of a fixed collection of sites into classes. Give every site in a class the same letter from $\mathcal C$, chosen freely for each class. Unused sites have the empty letter. As the pattern increases, allow new sites and allow old classes to split. Each old class must be a union of new classes. This is a nested system since a letter can be copied to all the new parts and newly used sites may be empty. Select the first site of every class in a fixed order, as in Theorem 8.1. Its entire letter is a channel and the loads increase, proving sharpness. The factors here can themselves be obtained from fractional covers, few maximal columns or the preceding activation theorem, wherever the respective hypotheses hold and the empty row is present.

Even two sites and the binary alphabet illustrate a distinction from common maximization. Allow the first site alone on one input bit, the second alone on a different bit, and both independently if both are enabled. The two singleton-site fibers have different unique maximum coordinates under any finite prices. Nor can one fixed probability vector give the common weighted certificate on the observed bits for this pair. A uniform bit on the first fiber would require all the weight on the first site, and the second would require all the weight on the second site. For an example with changing ties, use four sites. Enable the tied pair $1,2$ on the first input bit and the tied pair $3,4$ on the second. When both bits and a third bit are present, release both ties and allow the full four-bit cube. The two single-trigger fibers again force incompatible supports for common weights or common maximizing coordinates. The full cube also prevents any fixed duplication of coordinates from accounting for the ties.

\section{Total prices for disjunctions of joint requirements}\label{sec:prices}

The preceding transport argument proves the entropy bound under general increasing gates. Here we prove a stronger conclusion for families constructed with disjunctions. An input may be tested for fullness in one disjunction and for nonemptiness in another. We adopt the total-price inequality (A) from \cite{ZF}, where the distinction between total and expected prices is essential.

\subsection{Statement}

Use finite union-closed families containing the empty set, on their unions as ground sets. For nonnegative point prices let $\lambda(D)$ be their sum on a row $D$, let $\Lambda$ be their total, and give $D$ probability $e^{-\lambda(D)}/Z$ with $Z$ the partition sum. All logarithms are natural. Put
\[
\tau(p)=-\ln(1-p),\quad f(p)=\ln(1/p),\quad
A(p)=\frac{f(p)-\tau(p)}{\tau(p)} .
\]
A family satisfies (A) if for every choice of prices and every $0<p<1/2$ for which each coordinate probability is at most $p$,
\[
 \Lambda\ge A(p)\ln Z. \tag{A}
\]

Take input families and output families on mutually disjoint sets, all satisfying (A). The input families are nontrivial. For each pair consisting of an output and an input, choose any one of the following tests on the input.

\begin{enumerate}
\item It is nonempty.
\item It is the full row.
\item The test always fails.

\end{enumerate}

Choose any input tuple. An output is free if any of its tests succeeds. Otherwise it must be empty. Allow all simultaneous choices and retain the input tuple itself. This family is union-closed by monotonicity of the tests.

\textbf{Theorem 9.1.} The resulting family satisfies (A). Its maximum entropy at cap $p$ divided by binary entropy $h(p)$ is nondecreasing on $(0,1/2]$. Hence every random row in this family of size $N$, with all coordinate probabilities bounded by $p\le1/2$, has entropy at most $h(p)\log_2 N$. If $N\ge2$ some point belongs to at least half the rows.

For example, partition any set of binary flags into committees of arbitrary sizes. An output may require unanimity in any one of several committees or a single vote from any of several others. Another output may swap the roles of these committees. Binary flags satisfy (A) by substitution, and (A) adds for products. The entire resulting family may itself be used as a factor in later applications. The activation theorem of Section 7.2 already treats general increasing events of individual nonempty indicators at the level of the sharp bound. Here the conclusion includes the total-price inequality and monotonicity.

\subsection{A scalar reserve for a full-row test}

Fix $0<p<1/2$ and put
\[
 d=1-2p,\qquad c=\frac{d}{A(p)},\qquad K(z)=z(2p-z),\qquad L=\ln2.
\]
We prove, for $0\le x<p$ and $r=(p-x)/(1-x)$,
\[
 \left[c\frac{A(r)-A(p)}{1+A(r)}-K(x)\right]f(r)
 \ \ge\ \frac d4\tau(x). \tag{9.1}
\]
We first record bounds on $c$. On the full interval $0<p<1/2$, $c/p^2$ decreases to $2L$. In fact writing $t=\ln((1-p)/p)$ gives
\[
c/p^2=2e^t\sinh(t)\ln(1+e^{-t})/t .
\]
The logarithmic derivative in $t$ is $1+\coth t-1/t-p/\tau(p)>0$, since $\tanh t<t$ and $\tau(p)>p$. In particular $c>p^2$.

We also need
\[
c/p\ge L-\tfrac45(1/2-p)=:d(p) \quad(1/4\le p\le1/2) . \tag{9.a}
\]
Use $\ln((1-p)/p)\le(1-2p)/\sqrt{p(1-p)}$, equivalent to $t\le2\sinh(t/2)$. Thus $c/p\ge g(p)=\tau(p)\sqrt{(1-p)/p}$. The derivative $g'=(1-\tau(p)/(2p))/\sqrt{p(1-p)}$ is positive decreasing on this interval, since $\tau(p)/p$ increases to $2L$. Now $g(1/2)=L$ and $g(1/4)=\sqrt3\ln(4/3)>2\sqrt3/7>L-1/5$. These comparisons use $\ln(4/3)>2/7$ and $11/16<L<347/500$, obtained from $\ln((1+z)/(1-z))=2\sum_{j\ge0}z^{2j+1}/(2j+1)$ at $z=1/7,1/3$ (for the upper bound sum the tail from $j=2$ with denominator $5$). Concavity proves (9.a), with the value at one half interpreted by continuity.

Since $1+A(r)=f(r)/\tau(r)$, the left side of (9.1) minus its right side equals
\[
 (c-K(x))\tau(x/p)+(3d/4+K(x))\tau(x)-K(x)f(p).
\]
Its constant term vanishes. The first three coefficients in powers of $x$ are
\[
\begin{aligned}
a_1&=c/p+3d/4-2pf(p),\\
a_2&=c/(2p^2)+p-3/2+f(p)-d/8,\\
a_3&=c/(3p^3)-(2-p)/3-d/12 .
\end{aligned}
\]
For the first, if $p\ge1/4$, substitute $L-(4/5)(1/2-p)$ for $c/p$. The resulting lower bound decreases to zero since its derivative is $13/10+2\ln p<0$. If $p\le1/4$, then $c/p\ge\sqrt{p(1-p)}$, and $\sqrt{p(1-p)}+3d/4\ge3/4$ by concavity and the endpoints. Also $2pf(p)\le L<3/4$ since this term increases up to $1/4$. For the second and third coefficients use $c/p^2\ge2L$, $p+f(p)\ge1/2+L$ and $2/3<L<3/4$.

For $n\ge4$ the coefficient is
\[
 p^{2-n}\left[\frac{c}{np^2}-\frac{n-3}{(n-1)(n-2)}\right]
 -\frac2{n(n-2)}+\frac{2p}{n(n-1)}-\frac{d}{4n} .
\]
The bracket is at least $1/(3n)$, and $2^{n-2}/3\ge2/(n-2)+1/4$ for $n\ge4$. This proves (9.1) by the convergent logarithm series.

\subsection{Two simultaneous tilts of one input}

On one nontrivial input satisfying (A), start with the price weights of total price $\Lambda_0$ and partition sum $V$. Give every nonempty row an additional factor $e^\alpha$ and the top a further factor $e^\beta$, with $\alpha,\beta\ge0$. Suppose the final law has cap $p$, partition sum $V'$, nonempty probability $t$ and full probability $T$. We claim
\[
 c\Lambda_0\ge d\ln V'+K(t)\alpha+K(T)\beta. \tag{9.2}
\]

After just the first tilt write $u$ for the nonempty probability and $q$ for the top probability. Then the intermediate log partition sum is $\tau(u)$ and $f(q)=\Lambda_0-\alpha+\tau(u)$. The second tilt is equivalent to forcing the top with probability $x=(T-q)/(1-q)$ and otherwise keeping the intermediate law. Thus
\[
 0\le x<p,\quad t=x+(1-x)u,\quad T=x+(1-x)q,\quad
 \ln V'=\tau(u)+\tau(x).
\]
The intermediate law has cap $r=(p-x)/(1-x)$, so $q\le r$. Strictness of $x<p$ follows since the original top has positive probability.

Define $R_*=[c(A(r)-A(p))/(1+A(r))-K(x)]f(r)\ge0$. We first prove
\[
 c\Lambda_0\ge d\tau(u)+K(t)\alpha+K(x)f(q)+R_*.
 \tag{9.d}
\]
In terms of the intermediate success probability this follows from a one-variable comparison. The identity used below is
\[
 R_*=[(c-K(x))A(r)-(d+K(x))]\tau(r).
\]

For this comparison only, rename the initial nonempty probability $q_0$ and the log tilt $\delta=\alpha$. Consider an input family with initial partition sum $V$, total price $\Lambda_0$ and nonempty probability $q_0=1-1/V$. Increase its nonempty probability to $u$, $q_0\le u<1$, keeping the initial law conditional on being nonempty. Suppose this new law has cap $r$. Put
\[
 \delta=\ln\frac{u(1-q_0)}{q_0(1-u)},\qquad t=x+(1-x)u.
\]
The number $t$ is the nonempty probability after further forcing the top with probability $x$.

\textbf{Auxiliary inequality.} We have
\[
 R_*+(d+K(x))\tau(u)+K(x)\Lambda_0
       +(K(t)-K(x))\delta\ \le\ c\Lambda_0 . \tag{9.b}
\]

First suppose $u\le r$. Since a top row of weight $e^{-\Lambda_0}$ contributes to $V-1$, we have $\Lambda_0\ge\ln((1-q_0)/q_0)=\ln((1-u)/u)+\delta$. So it suffices to show
\[
 (c-K(x))\ln((1-u)/u)-(d+K(x))\tau(u)
       +(c-K(t))\delta\ge R_*.
\]
The first two terms decrease with $u$ and suffice at $u=r$ by the definition of $R_*$. The last is nonnegative since $K(t)\le p^2<c$.

For $u\ge r$, write $k=u/q_0\ge1$. The initial law has cap $r/k$ since each share was multiplied by $k$. Thus $\Lambda_0\ge A(r/k)\tau(u/k)$. To prove the auxiliary inequality it suffices to substitute this lower bound for $\Lambda_0$ after moving $K(x)\Lambda_0$ to the right. Set $a=c-K(x)$ and $b=d+K(x)=(1-x)(d+x)$. Write $D(u\Vert q_0)$ for Bernoulli relative entropy. Since
\[
 D(u\Vert q_0)=u\delta-\tau(u)+\tau(q_0),\qquad
 bu+K(t)-K(x)=(1-x)^2u(1-u),
\]
the desired inequality after division by $u$ becomes
\[
 [a A(r/k)-b]\frac{\tau(u/k)}u
 +b\frac{D(u\Vert u/k)}u
 -(1-x)^2(1-u)\delta\ \ge\ R_*/u . \tag{9.c}
\]

Hold $k$ fixed. The coefficient $a A(r/k)-b$ is nonnegative by the definition of $R_*$ and monotonicity of $A$. The two quotients on the left increase in $u$ by convexity and vanishing of their numerators at zero, using joint convexity of relative entropy. Moreover $(1-u)\delta$ decreases, since its derivative is $1-1/w-\ln w\le0$ for $w=(k-u)/(1-u)\ge1$. The right side decreases. It therefore suffices to check $u=r$, with $q_0=r/k$. At this endpoint the substituted price $A(r/k)\tau(r/k)$ equals $\ln((1-q_0)/q_0)$ exactly. The algebra in the first case already proves the required inequality at this price. This endpoint argument compares scalar expressions, without presupposing a new feasible input law. This proves the auxiliary inequality.

Return to $q$, the intermediate probability of the top. Substitution of $f(q)=\Lambda_0-\alpha+\tau(u)$ turns (9.b) into (9.d).

To finish, vary $s=f(q)$ from $f(r)$ upwards with $x$ fixed. Write $T=x+(1-x)e^{-s}$ and $\beta=\ln(T/(T-x))$. Throughout this interval $T\le p$, so
\[
\frac{d}{ds}[K(T)\beta]
=x(2p-T)-2(p-T)(T-x)\beta\le K(x).
\]
At $s=f(r)$ we have $T=p$ and $\beta=\tau(x/p)$. But
\[
 K(x)f(r)+R_*=c\tau(x/p)+d\tau(x)\ge p^2\tau(x/p)+d\tau(x).
\]
Integration gives $K(x)f(q)+R_*\ge K(T)\beta+d\tau(x)$, proving (9.2).

\subsection{Charging overlapping disjunctions}

Fix prices on the constructed family giving cap $p$. Write $\Lambda_i$ for input price totals, $W_b$ for output partition sums, $P_b$ for output price totals, $F_b$ for the opening event and $s_b$ for its probability. After summing out the outputs, the input tuple has weights equal to the original product weights multiplied by $\prod_{b:F_b} W_b$.

Each input has three ordered states, empty, proper nonempty and full, with any impossible state omitted. For each output $b$ and input $i$ write $g_{bi}$ for the indicator on the state of input $i$ that suffices to open that output according to the chosen test. It is zero if that input has no test for this output. Then $F_b$ is the disjunction of these indicators.

Holding the state of input $i$ at $a$, sum the multiplier against the original product law on the other inputs. Denote the log of this average by $m_i(a)$. It is increasing. Thus the marginal of input $i$ has exactly the two tilts in (9.2), with parameters $\alpha_i,\beta_i$ the successive increases of $m_i$. If the middle state is missing, assign the entire increase to $\alpha_i$. Use $t_i,T_i,V'_i$ as in (9.2), omitting the common factor from $m_i$ at the empty state.

Let $\pi_i$ be the actual state probabilities. For $a<a'$ the change in the multiplier from changing only this state is the product of $W_b$ for previously disabled outputs whose test becomes true. Taking the expected ratio conditional on state $a$ under the actual law gives $\exp(m_i(a')-m_i(a))$, by cancellation. Hence Jensen gives
\[
 m_i(a')-m_i(a)\ge
 \sum_{b:g_{bi}(a')=1}\Pr(F_b^c\mid a)\ln W_b .
\]
Sum with weights $\pi_i(a)\pi_i(a')$ over $a<a'$. The left side charges each successive increase by the product of the probabilities on the two sides of its threshold. On the right, whenever $F_b$ fails all successful states $a'$ are strictly higher. Thus the right side sums to $\sum_b (1-s_b)\Pr(g_{bi}=1)\ln W_b$. Sum over $i$ and use the union bound to get
\[
 \sum_i [t_i(1-t_i)\alpha_i+T_i(1-T_i)\beta_i]
 \ge\sum_b s_b(1-s_b)\ln W_b. \tag{9.3}
\]

Each output satisfies $cP_b\ge s_b(s_b-2p)\ln W_b$. For $s_b\le2p$ this is immediate. Otherwise its initial law, used conditionally on activation, has cap $z=p/s_b<1/2$. Now $P_b\ge A(z)\ln W_b$ and $c A(z)\ge s_b^2(1-2z)$ by monotonicity of $c(p)/p^2$.

Let $V'_i$ denote the tilted partition sums. The entropy of the input tuple is at most the sum of its marginal entropies. Subtracting the expected input prices and adding the expected log multipliers therefore gives
\[
 \ln Z\le\sum_i(\ln V'_i-t_i\alpha_i-T_i\beta_i)+\sum_b s_b\ln W_b .
\]
Multiply by $d$ and use (9.2) and (9.3). Since $K(t)+dt=t(1-t)$, we get
\[
 d\ln Z\le c\sum_i\Lambda_i+\sum_b s_b(s_b-2p)\ln W_b
 \le c\left(\sum_i\Lambda_i+\sum_b P_b\right),
\]
which is (A).

Finally maximum entropy $M(p)$ is the minimum of $\ln Z+p\Lambda$ over prices. Indeed the objective is coercive for $p>0$ since $Z\ge1$, and its coordinate derivatives are $p$ minus the respective inclusion probabilities. At its minimum these are nonnegative and vanish on positively priced coordinates, giving feasibility and equality in the relative entropy bound. Thus $M$ is concave and the minimizing total price is a supergradient. Almost everywhere $hM'-Mh'=\Lambda\tau(p)-h'(p)\ln Z\ge0$ by (A). Local absolute continuity gives the asserted monotonicity up to half, where the support bound gives the sharp law. At zero the law is deterministic. The frequent-point conclusion follows by using the uniform law.

The committees form a fixed partition. Arbitrary overlapping conjunctions and the unrestricted union-closed sets conjecture remain outside this result.

\section{Consequences and limits of the methods}

\subsection{Products, iteration and the size of a subfamily}

Consider a finite sequence of constructions. At the bottom take Boolean cubes, or families containing the empty row that pass one of the tests in Sections 4--6. At later stages use disjoint copies of earlier families, and permit the assignment rule of Theorem 8.2 on each new collection of outputs. Different inputs at any level may be reused in arbitrarily many tests at that level. The resulting family is sharp by induction. Disjoint products satisfy the same conclusion by subadditivity. For an iterated price conclusion the starting blocks must satisfy (A) and one must keep the more specific tests in Theorem 9.1.

If $\mathcal D$ is any nonempty selection of rows from the resulting family, with uniform frequencies at most $p\le1/2$, we obtain
\[
 |\mathcal D|\le N^{h_2(p)}.
\]
The normalized logarithmic exponent cannot be lowered even if one restricts to the starting cubes. Take the layer of weight $\lfloor np\rfloor$ in the binary $n$-cube. Its uniform law has frequency at most $p$ and its size is at least $2^{nh_2(\lfloor np\rfloor/n)}/(n+1)$ by the mode argument of Section 3.7.

\subsection{Two remaining issues}

The cap theorem controls the entropy of a union by comparing to a real power. A large displacement in that comparison is inexpensive when the independent reserve is long. For caps near one half the reserve may have length zero. In particular the proof uses $b\ge22/23$ in the divergence estimate and in integrating the gain. It supplies no interpolation from the integer points to every cap near one half.

The structural arguments use extra information of two different kinds. Markers permit the recovery of portions of one row when the other row is inactive. The transport argument uses an exact count of the available outputs over each input. A general union-closed family can lose choices at a larger trace, as in the example of Section 6, and may have many incomparable maximal columns. An extension controlling these two effects simultaneously would address cases left outside the present theorems.

\paragraph{Provenance.}
The text and mathematical arguments were developed primarily with AI assistance. The proofs are mathematical arguments without formal verification.

\end{document}